\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage{iftex}
\ifPDFTeX
  \usepackage[T1]{fontenc}
  \usepackage{lmodern,amssymb,mathtools}
\else
  \usepackage{mathtools,fontspec,unicode-math}
\fi
\usepackage{booktabs,xcolor}
\usepackage[width=154mm,height=235mm,headheight=15pt,headsep=8mm,footskip=11mm]{geometry}
\usepackage[unicode,bookmarksopen=true,bookmarksnumbered=true]{hyperref}
\definecolor{marine}{RGB}{22,65,96}
\hypersetup{colorlinks=true,allcolors=marine,pdfauthor={Rui Hao},
  pdftitle={CGI 84 \textemdash\ Uniform Inverse-Square-Root Decay Fails for Radiation from the One-Dimensional \unichar{966}\unichar{8308} Kink}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}

\numberwithin{equation}{section}
\allowdisplaybreaks[1]
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\E}{\mathcal E}
\newcommand{\NF}{\mathcal N}

\newcommand{\Pc}{P_{\rm c}}
\newcommand{\ii}{\mathrm i}
\newcommand{\e}{\varepsilon}
\newcommand{\ep}{\mathrm e}
\newcommand{\wh}{\widehat}
\newcommand{\wt}{\widetilde}
\newcommand{\ov}{\overline}
\newcommand{\ga}{\gamma}
\newcommand{\ka}{\kappa}
\newcommand{\la}{\lambda}
\newcommand{\om}{\omega}
\newcommand{\Om}{\Omega}

\newcommand{\ko}{k_\ast}
\newcommand{\conj}{\mathrm{c.c.}}
\newcommand{\re}{\operatorname{Re}}
\newcommand{\im}{\operatorname{Im}}
\newcommand{\tr}{\mathfrak a}
\newcommand{\Ts}{\mathcal T}
\newcommand{\bb}{\mathcal B}
\newcommand{\Ll}{\mathcal L}
\newcommand{\pair}[2]{\langle #1,#2\rangle}
\newcommand{\br}[1]{\langle #1\rangle}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\ind}{\mathbf 1}
\newcommand{\sech}{\operatorname{sech}}
\newcommand{\diag}{\operatorname{diag}}

\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\pv}{\operatorname{pv}}
\newcommand{\HS}{\mathrm{HS}}
\newcommand{\D}{\partial}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\loc}{\mathrm{loc}}
\newcommand{\free}{\mathrm{lin}}
\newcommand{\rightp}{P_\ast}

\newcommand{\Ai}{\mathcal A}

\title[Uniform decay for radiation from the \(\phi^4\) kink]{CGI 84 --- Uniform Inverse-Square-Root Decay Fails\\
for Radiation from the One-Dimensional \(\phi^4\) Kink}
\author{Rui Hao}
\date{January 1, 2027}
\begin{document}

\begin{abstract}
We study radiation generated by a small excitation of the internal mode of the classical one-dimensional \(\phi^4\) kink. For initial data of size \(\e\) on a fixed pure-mode ray, we obtain a lower bound of order \(\e^2\) for the radiation amplitude near each of the two second-harmonic rays at every time between \(\e^{-4}\) and \(c\e^{-19/4}\). Consequently the supremum over the initial amplitudes is bounded below by a constant times \(t^{-8/19}\). This rules out a uniform \(t^{-1/2}\) estimate with any fixed logarithmic loss. We derive a focusing cubic Schr\"odinger equation for the outgoing packets on the time scale \(\e^{-4}\). Its initial profile carries the logarithmic phase of the damped internal mode and has nonreal Zakharov--Shabat spectrum. On the longer interval we control the transmission coefficient of a localized part of the exact Klein--Gordon solution. A second spectral test recovers enough of the packet mass to give a lower bound for the displacement at a single time. The result concerns uniformity over amplitudes and leaves the asymptotic decay of each fixed solution open.
\end{abstract}
\maketitle
\begin{center}\small
This is the eighty-fourth paper in the series \emph{Complex Geometry of Integers}.
\end{center}

\section{Introduction}\label{sec:intro}
Excite just the internal vibration of a kink. What happens to the
outgoing radiation if we divide the initial amplitude by \(16\)?
For a fixed direction of excitation, Theorem~\ref{th:main} gives a
time interval on which both outgoing packets have a peak of at least
\(c_0\e^2\) at every time. Its endpoints are \(\e^{-4}\) and
\(c\e^{-19/4}\). Replacing a sufficiently small \(\e\) by \(\e/16\)
moves the start and end times out by factors of \(65{,}536\) and
\(524{,}288\), respectively. The guaranteed peak drops by a factor of
\(256\). Thus, at the respective end times, the lower bound on the
constant needed in a \(C t^{-1/2}\) estimate increases by a factor of
\[
            \frac{\sqrt{524{,}288}}{256}=2\sqrt2.
\]
Repeating this comparison rules out a common \(C\). The calculation
compares lower bounds for different initial amplitudes. The eventual
decay of a single solution remains open.

Consider the classical scalar field equation
\begin{equation}\label{eq:original}
 \phi_{t_0t_0}-\phi_{x_0x_0}=\phi-\phi^3,\qquad
 K(x_0)=\tanh(x_0/\sqrt2).
\end{equation}
We use \(t=t_0/\sqrt2\), \(x=x_0/\sqrt2\) and write
\(\phi(t_0,x_0)=H(x)+u(t,x)\), where \(H=\tanh x\). With \(S=\sech x\) and \(b=6H\), the perturbation satisfies
\begin{equation}\label{eq:kg}
 u_{tt}+Lu=-bu^2-2u^3,\qquad
 L=-\D_x^2+4-6S^2 .
\end{equation}
The odd subspace excludes the even translation mode \(S^2\) and the even threshold resonance \(3H^2-1\). The remaining bound state is
\[
 Y=\sqrt{3/2}\,SH,\qquad \norm Y_2=1,\qquad
 LY=\la^2 Y,\qquad \la=\sqrt3 .
\]
For real odd solutions we set
\[
 q=\pair Yu,\quad r=\Pc u=u-qY,\quad \rho=r_t,\quad
 \Pc=I-Y\otimes Y .
\]
Here and below a pairing with a fixed real test function is linear in the second slot. The continuous dispersion relation \(\om(k)=\sqrt{4+k^2}\) meets the second harmonic at two frequencies. We write
\begin{equation}\label{eq:constants}
 \Om=2\la,\qquad \ko=\sqrt8,\qquad v=\om'(\ko)=\ko/\Om=\sqrt{2/3}.
\end{equation}
In the convention \(\exp(\ii\om(k)t+\ii kx)\), the right-moving carrier has frequency \(-\ko\).

\subsection{Main result}
Fix \(\alpha_0\in\C\setminus\{0\}\). The data on the pure internal-mode ray are
\begin{equation}\label{eq:data}
 (u,u_t)(0)=\e(2\re\alpha_0\,Y,-2\la\im\alpha_0\,Y).
\end{equation}
We use the amplitude \(\e\) throughout, so that the size in any fixed polynomially weighted Sobolev norm of these data is a fixed multiple of \(\e\).

\begin{theorem}\label{th:main}
There exist \(c,c_0,\e_1>0\), depending only on \(\alpha_0\) and the equation, such that the solution of \eqref{eq:kg} with data \eqref{eq:data} satisfies, for \(0<\e<\e_1\),
\begin{equation}\label{eq:main}
 \min_{\sigma=\pm1}\ \sup_{|x-\sigma vt|\le 3\e^{-11/4}}
 |r(t,x)|\ \ge c_0\e^2
 \qquad \big(\e^{-4}\le t\le c\e^{-19/4}\big).
\end{equation}
The same assertion holds with \(u\) in place of \(r\).
\end{theorem}

The radius in \eqref{eq:main} is \(o(t)\) uniformly on the stated interval. The point where the bound is attained may vary with time. In the physical coordinates of \eqref{eq:original}, both time endpoints and the tube radius are multiplied by \(\sqrt2\), while the speed \(v\) is unchanged.

\begin{corollary}\label{cor:uniform}
Write \(r_\e\) for the radiation in Theorem~\ref{th:main}. For every \(\e_\ast>0\) sufficiently small and all sufficiently large \(t\),
\begin{equation}\label{eq:family}
 \sup_{0<\e<\e_\ast}\norm{r_\e(t)}_\infty\gtrsim t^{-8/19}.
\end{equation}
For every \(\sigma>8/19\) and every \(A\in\R\), the bound
\(\norm{r_\e(t)}_\infty\le C t^{-\sigma}(\log(2+t))^A\) for \(t\ge1\)
fails with a common \(C\) on this ray. Both statements apply to \(u_\e\) as well.
\end{corollary}

\begin{proof}
Choose \(\e=(c/t)^{4/19}\) in \eqref{eq:main}. The lower endpoint condition holds for large \(t\), and \(t^{\sigma-8/19}\) dominates every fixed power of \(\log(2+t)\).
\end{proof}

In particular, an estimate at exponent \(1/2\) with an amplitude-dependent constant requires
\(\sup_{t\ge1}\sqrt t\,\norm{r_\e(t)}_\infty\gtrsim\e^{-3/8}\).
For fixed \(\e\), Theorem~\ref{th:main} gives no information beyond the upper endpoint in \eqref{eq:main}.

The proof also gives a bound for data with an independent radiation component. Denote by \(E\) the real energy space \(H^1(\R)\times L^2(\R)\). For \(b_0>0\) put
\[
 P_{b_0}(t)=\sup_{|x-vt|\le b_0\e^{-11/4}}|r(t,x)|.
\]
\begin{theorem}\label{th:sample}
Add \(\e h\) to the right side of \eqref{eq:data}, where \(h\in E\) is fixed, odd, and \(\Pc h=h\) componentwise. With constants also allowed to depend on \(h\), for \(0<\e<\e_1\),
\begin{equation}\label{eq:sample}
 P_5(t)+P_5(t+s_\ast)\ge c_0\e^2,\qquad
 s_\ast=\frac{\pi}{2\Om},\qquad \e^{-4}\le t\le c\e^{-19/4}.
\end{equation}
The same conclusion holds on the left and for the full perturbation.
\end{theorem}

\subsection{Background}
Kowalczyk, Martel and Mu\~noz \cite{KMM} proved local asymptotic stability for small odd energy perturbations. Their spacetime bound on the internal mode and the localized radiation is the global nonlinear input to the present argument. Delort and Masmoudi \cite[Theorem 2.1.1]{DM} proved dispersive upper bounds in the whole space on intervals of length \(\e^{-4+\delta}\), with fixed \(\delta>0\), for smooth localized odd data. In their mass-one coordinates the radiation bound has the form \(C s^{-1/2}(\e^2\sqrt{s})^\vartheta\), with \(0<\vartheta<1/2\). The family \eqref{eq:data} meets their regularity and weight conditions after a fixed normalization. The lower bound \eqref{eq:main} starts on the next time scale.

Barashenkov and Oxtoby \cite{BO} derived a formal damped amplitude equation and outgoing second harmonics for a wobbling kink. Germain and Pusateri \cite{GP} treated a related problem for the radiation with the internal mode projected out. Chen, Diebou, Kairzhan and Pusateri \cite[Sections 1.2 and 2.2]{CDKP} proved global estimates for a model with a localized quadratic term and a quartic far-field interaction. In \eqref{eq:kg}, \(b\) tends to different nonzero constants at the two ends, and the direct cubic term and the iterated quadratic term both contribute at leading order.

Chen and Yang \cite[Section~5]{CY} use a quadratic normal form and
local smoothing for the radiation of a planar kink in two space
dimensions. There the internal mode propagates along the wall.
Here the discrete internal mode excites two outgoing packets in one
space dimension.

The derivation of a Schr\"odinger equation for prepared Klein--Gordon wave packets has a substantial literature. We refer to D\"ull \cite{Dull} for a normal form approach in a quasilinear setting. In the present problem the internal mode creates the packets. Their limiting envelope has a jump and a tail of order \(|y|^{-1}\). We use the Zakharov--Shabat system \cite{ZS} and the conservation of its transmission coefficient, a method also used to construct low-regularity conserved energies \cite{KT}. We give the spectral estimates used below, including the variation formula along forced trajectories.

\subsection{Two time scales and the role of the phase}
Set
\begin{equation}\label{eq:scales}
 \mu=\e^2,\quad \theta=\Om t-\ko x,\quad
 y=\mu(x-vt),\quad \tau=\mu^2t .
\end{equation}
During release, \(s=\mu t\) is the natural time. The leading internal amplitude is
\(\alpha_0(1+2\ga|\alpha_0|^2s)^{-1/2+\ii\ka/(2\ga)}\)
with \(\ga>0\), \(\ka<0\). Its square has a bounded primitive in \(s\) because \(\ka\ne0\). This cancellation controls a single resonant source. On the longer scale \(\tau\), radiation interacts with itself. The right-moving envelope satisfies
\begin{equation}\label{eq:nls}
 2\ii\Om a_\tau-(1-v^2)a_{yy}=24|a|^2a .
\end{equation}
The coefficient \(24\) includes the contribution \(-6\) from the direct cubic and \(30\) from two quadratic interactions. The resulting focusing equation has a nonreal spectral point for the specific outgoing profile produced by the kink.

Sections~\ref{sec:normal}--\ref{sec:critical} derive the profile and justify \eqref{eq:nls} on bounded \(\tau\)-intervals. Section~\ref{sec:scattering} proves the spectral assertion. Corollary~\ref{cor:short} already excludes a common \(t^{-1/2}\) bound using only these sections. For \(\tau\ge1\) we evaluate the transmission coefficient on a localized, frequency-restricted half-wave of the exact solution. Sections~\ref{sec:wave}--\ref{sec:variation} control its variation with the following choices of tube radius, bandwidth and time horizon in the scaled variables,
\begin{equation}\label{eq:choices}
 R=\mu^{-3/8},\qquad N=\mu^{-7/8},\qquad T=c\mu^{-3/8}.
\end{equation}
Section~\ref{sec:readout} uses two spectral observations. A nonreal zero forces a fixed amount of mass above a positive amplitude. Evaluation at a large, fixed imaginary parameter recovers almost all of the outgoing mass. The energy available on a pure-mode ray then determines the displacement at each time.

\section{A quadratic normal form and a uniform spacetime estimate}\label{sec:normal}

We write \(\norm{\cdot}_{E_\beta}\) for the \(L^2\) norm of
\(\ep^{\beta|x|}(w,w_x,p)\) for a pair \((w,p)\), and put \(\beta=1/4\) unless indicated otherwise. All constants may depend on a fixed upper bound for the initial energy norm divided by \(\e\). Only fixed auxiliary parameters occur in subscripts of implicit constants. The estimates below hold for smooth data and extend by energy approximation. The cubic equation is locally well posed in \(E\) by the one-dimensional Sobolev embedding and the energy estimate. The conserved energy relative to the kink is
\begin{equation}\label{eq:energy}
 E_L(u,u_t)+\int_{\R}(2Hu^3+u^4/2)\dd x,\qquad
 E_L(w,p)=\tfrac12(\norm p_2^2+\pair{Lw}w).
\end{equation}
The spectral gap on odd functions and continuity imply global smallness. Write
\[
 G=bY^2,\quad g=\Pc G,\quad d=\pair YG,\quad e=2\int_{\R}Y^4\dd x,
 \qquad \ell(t)=\norm{(r,\rho)}_{E_{-\beta}} .
\]
The exact projected equations are
\begin{equation}\label{eq:split}
\begin{aligned}
 q''+\la^2q&=-dq^2-2q\pair gr-eq^3+\mathcal R_q,\\
 \mathcal R_q&=-\pair Y{br^2+6q^2Y^2r+6qYr^2+2r^3},\\
 r_{tt}+Lr&=-gq^2-\Pc\big(2bqYr+br^2+2(qY+r)^3\big).
\end{aligned}
\end{equation}
We use the following bounds on the whole time axis,
\begin{equation}\label{eq:kmm}
\begin{split}
 \sup_t\big(|q|+|q'|+\norm{(r,\rho)}_E\big)&\lesssim\e,\\
 \norm{\ell}_{L^2_t}+\norm{q^2}_{L^2_t}+\norm{(q')^2}_{L^2_t}&\lesssim\e .
\end{split}
\end{equation}
The second line follows from \cite[Proposition 5.1, (5.3)--(5.5)]{KMM}. Under our change of coordinates the weight in the squared norm there becomes \(\sech(x/2)\), comparable to \(\ep^{-|x|/2}\). Their corrected radiation differs from \((r,\rho)\), up to fixed coordinate factors, by localized terms of size \(O(q^2+(q')^2)\) in the weighted norm. The fourth-power bound on the discrete variables controls that difference.

One can also use the uncorrected radiation variables in Kowalczyk and
Martel \cite[Example~1 and Section~6, p.~22]{KM}. Their integrated
bound on \(M\) applies to the classical potential in
\eqref{eq:original}. In our coordinates the weight satisfies
\(\sigma_A(\sqrt2 x)=\sech(2\sqrt2 x/A)\ge\ep^{-|x|/4}\)
for \(A\ge8\sqrt2\). With the same sign for the normalized eigenfunction,
their mode coordinates are \(z_1=2^{1/4}q\) and
\(z_2=2^{1/4}q'/\sqrt3\). The time and space changes contribute only
constant factors to the integral. This gives the second line of
\eqref{eq:kmm} directly.

\subsection{The continuous linear flow}
Let \(\Ai(w,p)=(p,-Lw)\) and \(L_0=-\D_x^2+4\). The operator
\(\mathcal D=(\D_x+H)(\D_x+2H)\) satisfies
\[
 \mathcal D^*\mathcal D=L(L-3),\qquad
 \mathcal D\mathcal D^*=(-\D_x^2+1)L_0,\qquad \mathcal D L=L_0\mathcal D .
\]
The kernel of \(\mathcal D\) is spanned by \(S^2,Y\), as follows by solving the two first-order equations. Consequently \(\mathcal D^*(\mathcal D\mathcal D^*)^{-1/2}\) is a parity-preserving unitary map from free \(L^2\) onto the continuous subspace. With the unitary Fourier convention, the distorted plane waves and coefficients are
\begin{equation}\label{eq:jostKG}
 E_k(x)=\frac{\ep^{\ii kx}(3H^2-1-k^2-3\ii kH)}
                   {\sqrt{2\pi(k^2+1)(k^2+4)}},\qquad
 \wh f(k)=\int_{\R}\ov{E_k(x)}f(x)\dd x .
\end{equation}
We specify the ordinary Fourier transform explicitly when both transforms occur. On the odd subspace \(L\ge3\), and the energy norm of the continuous component is equivalent to the \(L^2_k\) norm of \((\om\wh w,\wh p)\).

\begin{lemma}\label{lem:lin}
On \(I=[t_1,t_2]\), let \(X\) have odd continuous data and solve
\(X_t=\Ai X+\Pc(F_1+F_2)\), with both forcing pairs odd. Then
\begin{equation}\label{eq:lin}
 \norm X_{L^\infty_I E}+\norm{X_1}_{L^4_I L^\infty_x}
 \lesssim \norm{X(t_1)}_E+\norm{F_1}_{L^2_I E_\beta}+\norm{F_2}_{L^1_I E}.
\end{equation}
The constant is independent of the interval.
\end{lemma}
\begin{proof}
For the homogeneous displacement, split into dyadic frequency bands \(D\ge1\), with the lowest band containing zero. On each band the kernel of the half-wave operator composed with its adjoint is bounded by
\(C D^{3/2}|t-s|^{-1/2}\). Indeed, \(\om''=4/\om^3\), and after leaving the spatial exponential in the phase the coefficients in \eqref{eq:jostKG} have uniformly bounded total variation on the band. The second derivative estimate for oscillatory integrals and one-dimensional fractional integration in time from \(L^{4/3}\) to \(L^4\) give a cost \(C D^{3/4}\) from spectral \(L^2\) to \(L^4L^\infty\), by duality. Summing with the energy weight costs the square summable sequence \(D^{-1/4}\). The energy bound follows from the spectral representation. Minkowski's inequality treats \(F_2\).

For every subinterval \(J\subset I\),
\begin{equation}\label{eq:dual}
 \left\|\int_J\ep^{-s\Ai}\Pc F_1(s)\dd s\right\|_E
 \lesssim \norm{F_1}_{L^2_J E_\beta}.
\end{equation}
Extend the input by zero in time. The spectral expression samples its temporal Fourier transform at \(\pm\om(k)\) and pairs it in space with \(E_k\). For \(|k|\le1\) the odd part of \(E_k\) is bounded by \(C|k|\br x\). Its square absorbs the Jacobian \(\om(k)/|k|\) on each half-axis. At high frequencies, the extra factor \(\om(k)\) on the first component can be transferred to one spatial derivative by integration by parts in the exponential. The coefficients and their first spatial derivatives are bounded. Weighted Cauchy--Schwarz in space followed by temporal Plancherel proves \eqref{eq:dual}.

For the retarded energy bound take \(J=[t_1,t]\). For the spacetime bound, divide \(I\) recursively into intervals of equal input \(L^2 E_\beta\) mass. Pair the left input half of each interval with its right output half. At level \(n\), disjoint outputs give a factor \(O(2^{n/4}2^{-n/2})\) times the full norm by the homogeneous estimate and \eqref{eq:dual}. The sum covers \(s<t\) up to a null set. A strictly positive integrable density of arbitrarily small mass may be added to handle zero-input intervals.
\end{proof}

\subsection{A real quadratic change of variables}
Set \(V=-6S^2\), \(F_{\rm w}=\rho_t+L_0r\). Let \(T_0\) be the bilinear Fourier multiplier in the ordinary spatial variables with symbol \(1/D\), where
\[
 D(\eta,\zeta)=48+16(\eta^2+\eta\zeta+\zeta^2).
\]
Our convention gives the pointwise product for symbol one. Rationalizing the four free time phases gives
\[
 \frac{1}{\om(\eta+\zeta)^2-(\sigma\om(\eta)+\sigma'\om(\zeta))^2}
 =\frac{4-2\eta\zeta-2\sigma\sigma'\om(\eta)\om(\zeta)}{D(\eta,\zeta)}
\]
for \(\sigma,\sigma'\in\{1,-1\}\). Define real quadratic forms
\begin{align*}
 B&=4T_0(r,r)+2T_0(r_x,r_x)+2T_0(\rho,\rho),\\
 C&=-8T_0(\rho,r)+4\D_x T_0(\rho,r_x).
\end{align*}
Direct differentiation, using \(r_t=\rho\), yields
\begin{equation}\label{eq:nfidentity}
 B_t=C+4T_0(F_{\rm w},\rho),\qquad
 C_t+L_0 B=r^2-8T_0(F_{\rm w},r)+4\D_xT_0(F_{\rm w},r_x).
\end{equation}
In the free part of the second identity the symmetrized \(\rho\rho\) numerator is
\(-8-2(\eta+\zeta)^2+2(4+(\eta+\zeta)^2)=0\). The \(rr\) numerator is \(D\). In particular no time derivative of \(F_{\rm w}\) occurs.

The kernels of \(T_0\) and \(\D_x T_0\) in the two shifts \(z=(z_1,z_2)\) are bounded by \(C(1+|z|^{-1})\ep^{-|z|}\). Indeed the heat representation of \(1/D\) has a Gaussian with covariance determined by a matrix of eigenvalues \(8,24\). Before integration in the heat parameter \(s\), the kernel is bounded by \(Cs^{-1}\exp(-48s-|z|^2/(96s))\), and its first derivatives have the additional factor \(C|z|/s\). Integration gives the claimed bound. Both operators map \(L^\infty\times L^2\) and \(L^2\times L^\infty\) to \(L^2\). They also map \(L^2\times L^2\) to \(L^2\). On \(|z|\sim h\le1\) bound the first integral over shifts of length \(O(h)\) in \(L^\infty\) by \(C\sqrt h\norm f_2\) and the second in \(L^2\) by \(Ch\norm g_2\). Multiplication by \(Ch^{-1}\) gives a summable dyadic bound. Any weight \(\ep^{\pm\beta|x|}\) can be moved to one input at cost \(\ep^{\beta|z|}\). In particular
\begin{equation}\label{eq:quadsmall}
 Z=(W,\Pi)=(r+bB,\rho+bC),\qquad
 \norm{Z-(r,\rho)}_E\lesssim\e^2,\qquad
 \norm{Z-(r,\rho)}_{E_{-\beta}}\lesssim\e\ell .
\end{equation}
Both \(B,C\) are even for odd inputs. Thus \(Z\) is odd, although it need not be orthogonal to \(Y\).

For a pair \((w,p)\) put \(J(w)=-bw^2\) and set
\begin{equation}\label{eq:nonlin}
 \NF(w,p)=
 \binom{4bT_0(J(w),p)}
 {-2w^3+b[-8T_0(J(w),w)+4\D_x T_0(J(w),w_x)]}.
\end{equation}
\begin{lemma}\label{lem:nf}
The transformed equation is
\begin{equation}\label{eq:zeq}
 Z_t=\Ai Z+(0,-gq^2)+\NF(r,\rho)+R_{\loc}+R_4,
\end{equation}
where
\begin{align}
 \norm{R_{\loc}(t)}_{E_\beta}&\lesssim\e(\ell+q^2),&
 \norm{R_4(t)}_E&\lesssim\e\norm r_\infty^3,\qquad
 \norm{\NF(r,\rho)}_E\lesssim\e\norm r_\infty^2 .\label{eq:Rbounds}
\end{align}
For a reference pair \((w,p)\), let \(m=\norm w_\infty+\norm{w_x}_\infty+\norm p_\infty\). Then
\begin{equation}\label{eq:lip}
 \norm{\NF(r,\rho)-\NF(w,p)}_E
 \lesssim (\norm r_\infty^2+m^2)\norm{(r-w,\rho-p)}_E.
\end{equation}
\end{lemma}
\begin{proof}
Let \(M=2bqYr+2[(qY+r)^3-r^3]\) and
\(D_1=-\Pc M+Y\pair Y{br^2+2r^3}\).
Then \(F_{\rm w}=-Vr-gq^2+D_1+J(r)-2r^3\) and
\(\norm{\ep^{\beta|x|}D_1}_2\lesssim\e(\ell+q^2)\).
Equation \eqref{eq:nfidentity} cancels \(J(r)\) against \(br^2\). In the terms of \eqref{eq:nonlin} linear in \(J\), replacing \(J\) by \(-Vr-gq^2+D_1\) gives the bilinear part of \(R_{\loc}\). Its remaining part is
\((0,D_1+(Vb-b'')B-2b'B_x)\).
Replacing \(J\) by \(-2r^3\) in the same terms gives \(R_4\). The kernel estimates prove \eqref{eq:Rbounds}. For \eqref{eq:lip} place \(J(r)\) in \(L^\infty\) and the difference of the other inputs in \(L^2\). Pair \(J(r)-J(w)\) in \(L^2\) with the reference input in \(L^\infty\). For the first component the spatial derivative acts on the outer coefficient or on the kernel. This order requires only the energy bound on \(\rho\).
\end{proof}

\begin{proposition}\label{prop:windows}
For each fixed \(T_0'>0\) and every interval \(I\) of length at most \(T_0'\e^{-4}\),
\begin{equation}\label{eq:window}
 \norm r_{L^4_I L^\infty_x}\le C_{T_0'}\e .
\end{equation}
Let \(S_L(t)=\sin(t\sqrt L)\Pc/\sqrt L\), and put
\(r_g(t)=-\int_0^t S_L(t-s)gq(s)^2\dd s\).
For data as in Theorem~\ref{th:sample}, with \(h=0\) allowed, write
\((r^\free,\rho^\free)=\ep^{t\Ai}h\). If \(0<b_1\le T_0'\e^{-4}\), then
\begin{align}
 \sup_{0\le t\le b_1}\norm{(r,\rho)-\e\ep^{t\Ai}h-(r_g,\D_t r_g)}_E
 &\lesssim_{T_0'}\e^2+\e^3\sqrt{b_1}, \label{eq:releasebound}\\
 \norm{\pair g{r-\e r^\free-r_g}}_{L^2(0,b_1)}
 &\lesssim_{T_0'}\e^2+\e^3\sqrt{b_1} .\label{eq:releaseobs}
\end{align}
\end{proposition}
\begin{proof}
Apply Lemma~\ref{lem:lin} to \(\Pc Z\). The \(L^2E_\beta\) norms of the quadratic forcing and \(R_{\loc}\) are \(O(\e)\) and \(O(\e^2)\) by \eqref{eq:kmm}. By \eqref{eq:quadsmall}, on an interval of length \(b_1\) we have, with \(X=\norm r_{L^4 L^\infty}\),
\[
 X\le C\e+C b_1^{1/4}\e^2+C\e b_1^{1/2}X^2 .
\]
Continuity closes this inequality on \(b_1\le c_1\e^{-4}\) for \(c_1\) small. A finite partition proves \eqref{eq:window}, independently of the starting time. Removing the initial linear flow and the quadratic source from the Duhamel formula now gives \eqref{eq:releasebound} using \eqref{eq:Rbounds}.

For the observation estimate, the homogeneous map from continuous energy data to the pairing of the displacement with \(g\) is bounded into \(L^2_t\). This follows by dualizing \eqref{eq:dual} in the energy inner product with the pair \((L_{\rm c}^{-1}g,0)\), where \(L_{\rm c}\) denotes the continuous restriction of \(L\). The first component is exponentially localized by the free inverse at zero and the identity \(L_0 L_{\rm c}^{-1}g=g-VL_{\rm c}^{-1}g\). This bound treats the initial correction and the \(L^1E\) forcing. For the localized forcing use
\begin{equation}\label{eq:gkernel}
 \norm{\ep^{-\beta|x|}\cos(t\sqrt L)g}_2+
 \norm{\ep^{-\beta|x|}S_L(t)g}_2\lesssim\br t^{-3/2}.
\end{equation}
In \eqref{eq:jostKG} the coefficient \(\wh g\) is odd, smooth and rapidly decreasing. Combining \(k\) and \(-k\) gives a second-order zero at zero. The change \(k\mapsto\sgn(k)\sqrt{\om(k)-2}\) reduces the low-frequency phase to a quadratic. Stationary phase and integration by parts away from zero cost only polynomial weights in \(x\), absorbed by the exponential. Time convolution with \eqref{eq:gkernel} is bounded on \(L^2\). Finally the localized observation of the quadratic correction is \(O(\e\ell)\) by \eqref{eq:quadsmall}.
\end{proof}

\section{The phase and profile of the emitted radiation}\label{sec:release}

\subsection{Spectral coefficients}
Define the real number \(N_0\) and the outgoing complex number \(M_2\) by
\[
 N_0=\pair g{L_{\rm c}^{-1}g},\qquad
 M_2=\pair g{(L_{\rm c}-12+\ii0)^{-1}g}.
\]
For the positive time phase used here the retarded integral has the \(+\ii0\) sign. The damping and frequency shift are
\begin{equation}\label{eq:gamma}
 \ga=-\frac{\im M_2}{\la},\qquad
 \ka=\frac{3e-10d^2/9-4N_0-2\re M_2}{2\la}.
\end{equation}

\begin{lemma}\label{lem:constants}
With \(F_g(k)=|\wh g(k)|^2\) one has
\begin{align}
 d&=\frac{9\sqrt{3/2}\,\pi}{16},\qquad e=\frac{18}{35},\qquad
 \norm g_2^2=\frac{36}{7}-d^2,\label{eq:de}\\
 F_g(k)&=\frac{9\pi k^4(k^2-2)^2(k^2+4)}
 {512(k^2+1)\sinh^2(\pi k/2)},\label{eq:density}\\
 N_0&=\int_{\R}\frac{F_g(k)}{4+k^2}\dd k,\qquad
 M_2=2\int_0^\infty\frac{F_g(k)-F_g(\ko)}{k^2-8}\dd k
      -\frac{\ii\pi F_g(\ko)}{\ko} .\label{eq:pv}
\end{align}
In particular \(0.060<\ga<0.061\) and \(-1.68<\ka<-0.56\).
\end{lemma}
\begin{proof}
The substitution \(z=\tanh x\) gives \eqref{eq:de}. For the continuous projection, \(\mathcal D Y=0\) and
\(\mathcal D G=-81HS^4+135HS^6\).
The free transforms \(J_n=\int\ep^{-\ii kx}S^n\dd x\) satisfy
\[
 J_2=\frac{\pi k}{\sinh(\pi k/2)},\qquad
 J_{n+2}=\frac{n^2+k^2}{n(n+1)}J_n,\qquad
 \int \ep^{-\ii kx}HS^n\dd x=-\frac{\ii k}n J_n.
\]
The first identity is the beta integral after the substitution \((1+\tanh x)/2\), and integration by parts gives the other two. Therefore
\begin{equation}\label{eq:ghat}
 \wh g(k)=\frac{-3\ii k(k^2-2)(k^2+4)J_2}{16\sqrt{2\pi(k^2+1)(k^2+4)}} .
\end{equation}
This proves \eqref{eq:density}. The scalar spectral formula, the two roots of \(k^2=8\), and \(\pv\int_0^\infty(k^2-8)^{-1}\dd k=0\) give \eqref{eq:pv}. In particular
\[
 F_g(\ko)=\frac{54\pi}{\sinh^2(\pi\sqrt2)},\qquad
 \ga=\frac{54\pi^2}{\sqrt{24}\sinh^2(\pi\sqrt2)}.
\]

Here are bounds sufficient for the spectral argument. We have \(\norm g_2^2<0.459\), \(4N_0\le\norm g_2^2\), and \(F_g(\ko)<0.10\). On \(k\ge2\),
\[
 F_g(k)\le \frac{9\pi}{512}\cdot1.6\cdot4.02\, k^8\ep^{-\pi k}<0.22 .
\]
The logarithmic derivative of \(F_g\) on that interval is
\[
 \frac4k+\frac{4k}{k^2-2}+\frac{2k}{k^2+4}
 -\frac{2k}{k^2+1}-\pi\coth(\pi k/2).
\]
The sum of the first four terms is between \(0\) and \(6\), since the last two have a nonpositive sum and \(4/k>2k/(k^2+1)\). Using \(\pi\coth(\pi)<3.16\) gives \(|F_g'|<0.70\). In the real integral in \eqref{eq:pv}, the absolute value of the contribution of \([0,2]\) is at most \(\max(\norm g_2^2/4,F_g(\ko))\). On \([2,4]\) use the derivative bound and cancel \(k-\ko\). On \([4,\infty)\) bound the two nonnegative numerators separately before taking their difference. This gives
\[
 |\re M_2|\le 0.115+\frac{2.80}{2+\sqrt8}
 +\max\left(\frac{\norm g_2^2}8,\frac{0.22}{\sqrt8}
             \log\frac{4+\sqrt8}{4-\sqrt8}\right)<0.84 .
\]
Substitution in \eqref{eq:gamma} proves the bounds. For example, the exponential estimates in the bounds for \(\ga\) and \(F_g(\ko)\) follow by using \(3.14159<\pi<3.14160\), \(1.41421<\sqrt2<1.41422\) and summing the exponential series through degree 24, bounding the remaining tail by the first omitted term divided by \(1-4.45/26\).
\end{proof}

\subsection{The release interval}
Let \(p=\ep^{\ii\la t}\) and
\[
 A=\tfrac12p^{-1}(q-\ii q'/\la),\qquad
 \alpha(s)=\alpha_0(1+2\ga|\alpha_0|^2s)^{-1/2+\ii\ka/(2\ga)} .
\]
Thus \(\alpha'=(-\ga+\ii\ka)|\alpha|^2\alpha\). In particular the resonant source in this approximation has the bounded primitive
\[
 \int_0^s\alpha(u)^2\dd u
 =\frac{\alpha_0^2}{2\ii\ka|\alpha_0|^2}
 \left[(1+2\ga|\alpha_0|^2s)^{\ii\ka/\ga}-1\right].
\]
Replacing \(\alpha^2\) by \(|\alpha|^2\) would give logarithmic growth. The phase in \(\alpha^2\) will also enter the limiting scattering problem.

\begin{proposition}\label{prop:internal}
For fixed \(M>0\) and the data of Theorem~\ref{th:sample},
\begin{equation}\label{eq:alpha}
 \sup_{0\le t\le M/\mu}|A(t)-\e\alpha(\mu t)|=o_M(\e).
\end{equation}
When \(h=0\) the error is \(O_M(\e^2)\). Here \(o_M\) is taken as \(\e\downarrow0\) with \(M\) fixed.
\end{proposition}

\begin{proof}
We give the calculation because the ratio \(\ka/\ga\) affects the position of the nonreal spectrum. Define \(z\) near zero by
\[
 A=z+\frac{d}{2\la^2}
 \left(pz^2-2p^{-1}|z|^2-\tfrac13p^{-3}\ov z^{\,2}\right).
\]
The real inverse function theorem applies uniformly in \(p\). Then \(q=q_1+q_2\) exactly, where
\[
 q_1=pz+\ov{pz},\qquad
 q_2=\frac d{3\la^2}(p^2 z^2+\ov{p^2 z^2})-\frac{2d}{\la^2}|z|^2.
\]
At fixed \(z\) the time derivative of the quadratic correction to \(A\) is \(\ii d p^{-1}q_1^2/(2\la)\). Using \eqref{eq:split} and inverting the real Jacobian yields
\begin{align}
 z'&=\frac{\ii p^{-1}}{2\la}
 (2dq_1q_2+e q_1^3+2q_1\pair gr)+E_0,
 &|E_0|&\lesssim |z|^4+|z|^2\ell+\ell^2 .\label{eq:zint}
\end{align}
Indeed \(|\mathcal R_q|\lesssim\ell^2+q^2\ell\), and the inverse Jacobian is \(I+O(|z|)\) after the quadratic cancellation. By \eqref{eq:kmm}, on the entire positive time axis,
\begin{align*}
 \norm z_\infty&\lesssim\e,\quad \norm z_4\lesssim\e^{1/2},
 \quad\norm{E_0}_1\lesssim\e^2,\quad
 \norm{z'}_{4/3}\lesssim\e^{3/2},\\
 \norm{(z^2)'}_1+\norm{(|z|^2)'}_1&\lesssim\e^2.
\end{align*}
For the \(L^{4/3}\) bound on \(E_0\) use also its \(O(\e^2)\) supremum bound.

Set \(K_g(s)=\pair g{S_L(s)g}\) and
\(H_j(s)=\int_s^\infty K_g(u)\ep^{-\ii j\la u}\dd u\) for \(j=0,\pm2\).
The second-order zero of \(F_g\) at the origin and rapid decrease at infinity give
\[
 K_g(s)=s^{-3/2}(c_+\ep^{2\ii s}+c_-\ep^{-2\ii s})+O(s^{-5/2})
 \quad (s\ge1).
\]
This is the first nonvanishing term of stationary phase in the coordinate used in \eqref{eq:gkernel}. Since \(|j\la|\ne2\), \(H_j=O(\br s^{-3/2})\). Inserting the factor \(\ep^{-\delta s}\) and letting \(\delta\downarrow0\) gives
\(H_0(0)=N_0\) and \(H_2(0)=M_2\), because the resolvent denominator is
\(\om(k)^2+(\delta+2\ii\la)^2\).

Put \(\eta=\pair g{r-r_g}\). The memory formula is
\(\pair gr=\eta-K_g*q^2\), with causal convolution. Replacing \(q^2\) by \(q_1^2\) costs \(O(\e^{3/2})\) in \(L^{4/3}\) by the bound on \(|z|^3\). For each coefficient \(b_j\) of \(p^j\) in \(q_1^2\), integration by parts gives
\[
 \int_0^t K_g(s)\ep^{-\ii j\la s}b_j(t-s)\dd s
 =H_j(0)b_j(t)-H_j(t)b_j(0)-(H_j*b_j')(t).
\]
The last two terms have \(L^{4/3}\) norm \(O(\e^2)\). Hence
\begin{equation}\label{eq:memory}
 \pair gr=\eta-M_2p^2z^2-2N_0|z|^2-\ov{M_2p^2z^2}+E_1,
 \qquad \norm{E_1}_{4/3}\lesssim\e^{3/2}.
\end{equation}
The coefficient of \(p|z|^2z\) inside the parentheses in \eqref{eq:zint}, omitting \(\eta,E_1\), is \(-10d^2/9+3e-4N_0-2M_2\). The first term comes from \(2dq_1q_2\) with \(\la^2=3\). Multiplication by \(\ii/(2\la)\) gives precisely \(-\ga+\ii\ka\).

Write the remaining oscillatory cubic terms in \(z'\) as \(\sum_{j\ne0}p^j P_j(z,\ov z)\). Subtracting \(\sum_{j\ne0}p^jP_j/(\ii j\la)\) from \(z\) gives \(z_\sharp\). The differentiated coefficients cost \(O(\int |z|^2|z'|)\lesssim\e^2\) by the preceding bounds. Thus
\begin{equation}\label{eq:sharp}
 z_\sharp'=(-\ga+\ii\ka)|z_\sharp|^2z_\sharp
 +\frac{\ii}{\la}(z\eta+\ov z\,p^{-2}\eta)+E_2,\qquad
 \norm{E_2}_{L^1(0,\infty)}\lesssim\e^2 .
\end{equation}
Here \(\norm{zE_1}_1\lesssim\e^2\), and the change in the cubic term is bounded by \(C|z|^5\).

On \([0,M/\mu]\), \eqref{eq:releaseobs} gives
\(\norm{\eta-\e\pair g{r^\free}}_2\lesssim_M\e^2\). The homogeneous observation \(j_h=\pair g{r^\free}\) belongs to \(L^2(0,\infty)\). Therefore
\(\e\int_0^{M/\mu}|j_h|\dd t=o_M(1)\), by cutting at a large fixed time and applying Cauchy--Schwarz on the tail. The two terms involving \(\eta\) in \eqref{eq:sharp} have total \(L^1\) cost \(o_M(\e)\), and \(O_M(\e^2)\) for \(h=0\). Now \(z_\sharp(0)=\e\alpha_0+O(\e^2)\), \(|A-z_\sharp|\lesssim\e^2\), and the cubic vector field is \(O(\e^2)\)-Lipschitz on the relevant ball. Gronwall's inequality proves the claim.
\end{proof}

\subsection{Identification of the emitted profile}
For \(f\in L^2(\R;\C)\), define the real triple \(\mathcal J_\e[f]\) at time \(t\) as follows. First form
\[
 (w_+,d_+,p_+)(x)=
 \mu\ep^{\ii\theta} f(\mu(x-vt))(1,-\ii\ko,\ii\Om)+\conj
\]
and set
\[
 \mathcal J_\e[f](t,x)=(w_+,d_+,p_+)(x)
                       +(-w_+,d_+,-p_+)(-x).
\]
The last two components retain only the derivatives of the carrier. This definition avoids differentiating a discontinuous envelope. Put
\begin{equation}\label{eq:a0}
 \begin{aligned}
 m_+(k)&=\frac{2-k^2-3\ii k}{\sqrt{(k^2+1)(k^2+4)}},&
 c_\ast&=\frac{\ii\sqrt{2\pi}}{2\Om v}m_+(-\ko)\wh g(-\ko),\\
 a_0(y)&=c_\ast\alpha_0^2\ind_{\{y<0\}}(1-\rho_0 y)^{-1+\ii\ka/\ga},&
 \rho_0&=\frac{2\ga|\alpha_0|^2}{v}.
 \end{aligned}
\end{equation}
Write \(\mathcal V(w,p)=(w,w_x,p)\) and \(t_M=M/\mu\).

\begin{lemma}\label{lem:front}
For fixed \(M>0\), in \((L^2_x)^3\) at time \(t_M\),
\begin{equation}\label{eq:front}
 \mathcal V\big((r,\rho)-\e\ep^{t_M\Ai}h\big)
   =\mathcal J_\e[a_0\ind_{\{-vM<y<0\}}](t_M)+o_M(\e).
\end{equation}
The profile has the energy normalization
\begin{equation}\label{eq:mass}
 |c_\ast|^2=\frac{\pi F_g(\ko)}{2\Om^2v^2},\qquad
 4\Om^2\norm{a_0}_2^2=2\la^2|\alpha_0|^2 .
\end{equation}
\end{lemma}
\begin{proof}
By \eqref{eq:alpha} the error in replacing \(q^2\) by
\(\mu(p^2\alpha(\mu t)^2+2|\alpha(\mu t)|^2+\ov{p^2\alpha(\mu t)^2})\)
is \(o_M(\e)\) in \(L^2(0,t_M)\). Equations \eqref{eq:lin} and \eqref{eq:releasebound} justify this replacement in the forced radiation. Splitting the sine propagator into its two exponentials gives a positive-time-frequency part
\begin{equation}\label{eq:positive}
 \frac{\ii}{2}\int_{\R}E_k(x)\frac{\wh g(k)}{\om(k)}
  \ep^{\ii\om(k)t_M}
  \int_0^M\alpha(s)^2\ep^{-\ii(\om(k)-\Om)s/\mu}\dd s\dd k
\end{equation}
and its conjugate, up to \(O_M(\mu)\) in energy. The discarded phases have detunings bounded away from zero, so one integration by parts in \(s\) suffices. The velocity has the additional factor \(\ii\om(k)\) in \eqref{eq:positive}, as follows directly from the cosine formula. Away from fixed neighborhoods of the two roots, the same integration by parts gives \(O_M(\mu)\).

Near \(-\ko\) set \(k=-\ko+\mu\xi\). The inner integral is bounded by \(C_M/(1+|\xi|)\) and tends to
\(\int_0^M\alpha(s)^2\ep^{\ii v\xi s}\dd s\). The outer phase, with the spatial exponential included, is \(\theta+\xi y+O(M\mu\xi^2)\). For each of the three powers of \(H\) in \eqref{eq:jostKG} use Plancherel in \(\xi\) and dominated convergence. Fourier inversion of the limiting inner integral gives
\[
 \frac{2\pi}{v}\alpha(-y/v)^2\ind_{\{-vM<y<0\}} .
\]
At \(t_M\), \(x=(y+vM)/\mu\) tends to \(+\infty\) almost everywhere on this support. Multiplication by the coefficients of \(H\) therefore gives their right limits in \(L^2_y\), and derivatives on those coefficients vanish in the same limit. Derivatives of the exponential give the two carrier multipliers in \(\mathcal J_\e\). The measure factor \(\mu\) and the \(L^2\) change of variables produce the overall factor \(\sqrt\mu=\e\). The positive root gives the odd reflection. This proves \eqref{eq:front}. Finally, \(|m_+(k)|=1\) and
\(\norm{a_0}_2^2=|c_\ast|^2 v|\alpha_0|^2/(2\ga)\). Equation \eqref{eq:gamma} gives \(\ga=\pi F_g(\ko)/(\ko\la)\), yielding \eqref{eq:mass}.
\end{proof}

\section{Convergence at the dispersive time scale}\label{sec:critical}

The time \(t_M\) of Lemma~\ref{lem:front} corresponds to \(\tau=M\mu\). We next propagate that identification to a fixed positive value of \(\tau\).

\begin{proposition}\label{prop:critical}
Let \(a\) be the \(L^2\) solution of \eqref{eq:nls} with data \eqref{eq:a0}. For fixed \(T_1>0\), define
\[
 D_\e(t)=|q(t)|+|q'(t)|
 +\left\|\mathcal V\big((r,\rho)-\e\ep^{t\Ai}h\big)
                -\mathcal J_\e[a(\mu^2t)](t)\right\|_{(L^2)^3}.
\]
Then for the data of Theorem~\ref{th:sample}, including \(h=0\),
\begin{equation}\label{eq:critical}
 \lim_{M\to\infty}\limsup_{\e\downarrow0}
 \sup_{M/\mu\le t\le T_1/\mu^2}\e^{-1} D_\e(t)=0.
\end{equation}
\end{proposition}

\subsection{Smooth comparison packets}
Divide \eqref{eq:nls} by \(2\Om\), and write \(D_0=(1-v^2)/(2\Om)\), \(c_3=12/\Om\). Its linear group maps \(L^2\) to \(L^\infty L^2\cap L^4L^\infty\) by the \(|\tau|^{-1/2}\) kernel bound and the duality argument of Lemma~\ref{lem:lin}. On an interval \(I\),
\[
 \norm{|a|^2a}_{L^1_I L^2}
 \le |I|^{1/2}\norm a_{L^4_I L^\infty}^2\norm a_{L^\infty_I L^2}.
\]
The analogous difference estimate, contraction on short intervals and conservation of \(\int|a|^2\) give global \(L^2\) well-posedness. One obtains mass conservation by smooth approximation, and the flow is uniformly continuous on bounded mass sets over fixed time intervals. Smooth compactly supported data give Schwartz solutions on bounded time intervals. To see persistence of the required seminorms, differentiate on the same short intervals and absorb the top derivative using the preceding estimate. For \(y^j\D_y^n a\) the commutator with \(\D_y^2\) produces only lower powers of \(y\), with total order at most \(j+n\). Assign the weight in the product to a factor of highest derivative order and use induction in the weight and then the derivative order.

Take \(f\in C_c^\infty\) close to \(a_0\) in \(L^2\) and let \(a_f\) be its solution. Put \(A_1=a_f(\mu^2(t-t_M),y)\). In the right-hand far field freeze both copies of \(b\) in \eqref{eq:nonlin} at \(6\). On \(A_1\ep^{\ii\theta}+\conj\) use multipliers \(\ii\Om,-\ii\ko\) for the velocity and spatial derivative of the positive carrier, with conjugate multipliers on its conjugate. Write \(n_{l,j}\) for the \(j\)-th harmonic coefficient in component \(l\) of the frozen cubic. The values of \(D\) at \((0,-\ko),(-2\ko,\ko),(-2\ko,-\ko)\) are \(176,432,944\). With \(b_1=2/176\), \(b_2=1/432\) this gives
\begin{equation}\label{eq:resonant}
\begin{aligned}
 n_{1,1}&=-144\ii\Om(b_1-b_2)|A_1|^2A_1,\\
 n_{2,1}&=[-6+288(b_1+b_2)-144\ko^2(b_2-b_1)]|A_1|^2A_1,\\
 n_{2,1}+\ii\Om n_{1,1}&=24|A_1|^2A_1 .
\end{aligned}
\end{equation}
The last coefficient is \(92/11+172/11=24\). For the third harmonic,
\[
 n_{1,3}=-144\ii\Om A_1^3/944,\qquad
 n_{2,3}=[-2+(288+432\ko^2)/944] A_1^3.
\]
Let \(B_3=(n_{2,3}+3\ii\Om n_{1,3})/(-32)=-55 A_1^3/236\), where \(4+9\ko^2-9\Om^2=-32\). Set
\begin{align*}
 U_+&=\mu A_1\ep^{\ii\theta}+\mu^3 B_3\ep^{3\ii\theta}+\conj,\\
 P_+&=\D_t U_+-\mu^3\left(\sum_{j=1,3} n_{1,j}\ep^{\ii j\theta}+\conj\right).
\end{align*}
Let \((U^{\rm p},P^{\rm p})\) be this pair minus its reflection in \(x\). The two factors of \(b\) have the same product in the left far field. The order \(\mu^2\) terms in \((\D_t^2+L_0)(\mu A_1\ep^{\ii\theta})\) cancel since \(\Om v=\ko\). The order \(\mu^3\) coefficient is
\(2\ii\Om\D_\tau a_f-(1-v^2)\D_y^2 a_f\) at the shifted time. Thus \eqref{eq:resonant} gives \eqref{eq:nls}. The subtraction in \(P_+\) keeps the first component of the cubic vector field in this calculation.

\subsection{Estimates for the comparison error}
Choose a smooth rapidly decreasing odd continuous pair \(h_1\) approximating \(h\) in \(E\), for instance by projection of a smooth odd approximation. Set
\[
 (U_0,P_0)=(U^{\rm p},P^{\rm p})+\e\ep^{t\Ai}h_1,\qquad
 I_M=[t_M,T_1/\mu^2].
\]
Write \((\D_t-\Ai)(U_0,P_0)-\NF(U_0,P_0)=\mathcal R_G+\mathcal R_L\), taking \(\mathcal R_L=(0,VU^{\rm p})\).
For fixed \(f,h_1,T_1\), there are numbers \(\delta_M\to0\) as \(M\to\infty\) such that
\begin{equation}\label{eq:trial}
\begin{aligned}
 \norm{\mathcal R_G}_{L^1(I_M;E)}&=o_M(\e),&
 \norm{\mathcal R_L}_{L^2(I_M;E_\beta)}&\le\delta_M\e,\\
 \norm{(U_0,P_0)}_{L^2(I_M;E_{-\beta})}&\le \delta_M\e+o_M(\e),&
 \limsup_{\e\downarrow0}\int_{I_M} m(t)^2\dd t&\le C_{T_1}.
\end{aligned}
\end{equation}
Here \(m=\norm{U_0}_\infty+\norm{\D_xU_0}_\infty+\norm{P_0}_\infty\), and the last constant depends only on \(T_1\) and a fixed bound for the masses and data norms.

We detail the estimates in \eqref{eq:trial}. The first omitted linear terms in the packet equations are \(O_f(\mu^4)\) times rapidly decreasing functions of \(y\) on bounded slow times. Their \(L^1 E\) cost is \(O_{f,T_1}(\mu^4\mu^{-1/2}\mu^{-2})\). In the cubic integrals keep the carrier exponentials at their shifted arguments. Replacing \(A_1(y-\mu z)\) by \(A_1(y)\) in \(L^2_y\) or \(L^\infty_y\) costs at most \(\mu |z|\) times the corresponding derivative norm. The kernels of \(T_0,\D_x T_0\) have a finite first moment, so the multiplier errors have the same bound as the omitted linear terms. This argument includes the first spatial derivative of the first component. Slow derivatives in \(P_+\) and higher harmonics carry at least one extra factor of \(\mu\).

The two centers have separation \(2v\mu t\) in envelope units. Products between the packets and coefficient errors from freezing \(b\) are \(O_{f,T_1}(\mu^{5/2}\br{\mu t}^{-4})\) in \(E\). Indeed, one distance to a center is at least \(vt\) for a mixed product. For a single right packet split at \(x=vt/2\), using its tail to the left and the exponential decay of \(b-6\) to the right. The other side is symmetric. Fixed powers of the shift variables in these estimates are absorbed by the kernel moments. The integral in \(t\) is \(O_{f,T_1}(\mu^{3/2})\). The packet in \(E_{-\beta}\) and the localized potential term in \(E_\beta\) are bounded pointwise by \(C_{f,T_1}\mu\br{\mu t}^{-4}\), whose \(L^2_t\) norm on \(I_M\) is at most \(C_{f,T_1}\e\br M^{-7/2}\).

For the smooth free pair \(\ep^{t\Ai}h_1\), the displacement, its derivative and the velocity are \(O_{h_1}(\br t^{-1/2})\) uniformly in \(x\) and \(O_{h_1}(\br t^{-3/2})\) in the corresponding negative exponential weights. These follow from \eqref{eq:jostKG} by the same oscillatory estimates as in Lemma~\ref{lem:lin} and \eqref{eq:gkernel}. Every cubic containing at least one factor from this pair costs at most
\[
 C_{f,h_1,T_1}\e\int_{I_M}\e t^{-1/2}(\mu+\e t^{-1/2})\dd t=o_M(\e)
\]
in \(L^1E\), by placing a free factor in \(L^\infty\). The integral of \(m^2\) for the principal packet is bounded by \(C\int_0^{T_1}\norm{a_f(\tau)}_\infty^2\dd\tau\). Extra envelope derivatives come with factors of \(\mu\), and the free contribution is \(O_{h_1}(\e^2|\log\e|)\). This proves \eqref{eq:trial}.

\subsection{The energy exchange}
\begin{proof}[Proof of Proposition~\ref{prop:critical}]
Write \((w,z)=Z-(U_0,P_0)\). The modified error energy is
\begin{equation}\label{eq:modenergy}
 \E=E_L(w,z)+\tfrac12\big((q')^2+3q^2\big)
      +dq^3/3+eq^4/4+q^2\pair gr .
\end{equation}
Oddness and \eqref{eq:kmm} imply
\(\E\asymp \norm{(w,z)}_E^2+|q|^2+|q'|^2\).
In differentiating \eqref{eq:modenergy} the source term and the internal feedback must be combined before estimation. Since \(z=\rho+bC-P_0\),
\begin{equation}\label{eq:cancel}
 -q^2\pair gz-2qq'\pair gr+(q^2\pair gr)'=q^2\pair g{P_0-bC}.
\end{equation}
Its absolute integral on \(I_M\) is \(O(\delta_M\e^2)+o_M(\e^2)\) by \eqref{eq:kmm}, \eqref{eq:quadsmall} and \eqref{eq:trial}. The integral of \(|q'\mathcal R_q|\) is bounded by
\(C\e\int(\ell^2+q^2\ell)\dd t\lesssim\e^3\).

For an error \(F=(F_1,F_2)\) pair \(Lw\) with \(F_1\) by one spatial integration by parts and pair \(z\) with \(F_2\). The resulting bound is \(C\norm{(w,z)}_{E_{-\beta}}\norm F_{E_\beta}\). Thus \eqref{eq:kmm}, \eqref{eq:quadsmall}, \eqref{eq:Rbounds} and \eqref{eq:trial} bound the time-integrated contribution of \(R_{\loc}-\mathcal R_L\) by
\(C(1+\delta_M)\delta_M\e^2+o_M(\e^2)\).
For \(R_4\), \eqref{eq:window} gives
\(\norm{R_4}_{L^1E}\lesssim_{T_1}\e^3\). The global error \(R_4-\mathcal R_G\) paired with the \(O(\e)\) energy difference costs \(o_M(\e^2)\). Finally \eqref{eq:lip} and \eqref{eq:quadsmall} give the pointwise bound
\[
 C(\norm r_\infty^2+m^2)(\E+\e^4)
\]
for the contribution of the cubic difference. The coefficient has a bounded time integral by \eqref{eq:window} and \eqref{eq:trial}.

Apply Gronwall's inequality with initial time \(t_M\). Proposition~\ref{prop:internal} and Lemma~\ref{lem:front} give
\begin{align*}
 \limsup_{\e\downarrow0}\sup_{I_M}\frac{\E}{\e^2}
 \ \le\ C_{T_1}\big(&|\alpha(M)|^2+
   \norm{a_0\ind_{\{-vM<y<0\}}-f}_2^2\\
 &+\norm{h-h_1}_E^2+(1+\delta_M)\delta_M\big).
\end{align*}
The limiting constant is independent of high norms of \(f,h_1\). Only terms that vanish at fixed \(f,h_1\) or in \(\delta_M\) used those norms. First send \(M\) to infinity at fixed \(f,h_1\), then let \(f\to a_0\) and \(h_1\to h\). For fixed \(M\), the slow-time shift \(M\mu\) disappears by continuity of \(a_f\) into \(L^2\). Uniform continuous dependence on bounded time intervals finishes the passage from \(a_f\) to \(a\). The carrier map has norm \(O(\e)\) from \(L^2_y\) to \((L^2_x)^3\). Envelope derivatives and the third harmonic contribute \(o_M(\e)\) for fixed smooth data. Together with \eqref{eq:quadsmall} these facts prove \eqref{eq:critical}.
\end{proof}

\section{Spectral information in the envelope}\label{sec:scattering}

Use the affine reflection \(X=1-\rho_0 y\), the time \(s=\rho_0^2\tau/(6\Om)\), and the real-linear map
\[
 Q(s,X)=(\Ts a)(X)=\frac6{\rho_0}\ep^{\ii\delta}\ov{a(\tau,(1-X)/\rho_0)} .
\]
Choose the constant phase \(\delta\) so that the coefficient of the initial profile is positive. By \eqref{eq:nls} and \eqref{eq:a0},
\begin{equation}\label{eq:standard}
 \ii Q_s+Q_{XX}+2|Q|^2Q=0,\qquad
 Q_{\rm in}(X)=\nu\ind_{\{X>1\}}X^{-1+2\ii h_\ast},
 \quad h_\ast=-\frac{\ka}{2\ga},\quad \nu=\frac{3v|c_\ast|}{\ga}.
\end{equation}
Equation \eqref{eq:mass} gives \(\nu^2=9v/(4\ga)\). Lemma~\ref{lem:constants} implies
\begin{equation}\label{eq:strict}
 30<\nu^2<31,\qquad 0<h_\ast<14 .
\end{equation}
Although the coefficient \(\rho_0\) depends on the initial amplitude direction, the potential \(Q_{\rm in}\) in \eqref{eq:standard} does not.

\subsection{A transmission coefficient on \texorpdfstring{\(L^2\)}{L²}}
For \(\im\zeta=\eta>0\) consider
\begin{equation}\label{eq:ZS}
 \Psi_X=\mathsf U\Psi,\qquad
 \mathsf U=-\ii\zeta J+V_Q,\quad J=\diag(1,-1),\quad
 V_Q=\begin{pmatrix}0&Q\\-\ov Q&0\end{pmatrix}.
\end{equation}
We use the analytic normalization whose zeros correspond to decaying solutions. For a smooth compactly supported \(Q\), write the incoming column as \(\Psi=\ep^{-\ii\zeta X}(A,B)^{\mathsf t}\), and the dual row as \(\ell_\ast=\ep^{\ii\zeta X}(C,D)\). The normalized equations are
\begin{equation}\label{eq:columns}
 \begin{aligned}
 A'&=QB,& B'&=-\ov Q A+2\ii\zeta B,&
 (A,B)(-\infty)&=(1,0),\\
 C'&=\ov QD,& D'&=-QC-2\ii\zeta D,&
 (C,D)(+\infty)&=(1,0).
 \end{aligned}
\end{equation}
Here the prime denotes \(\D_X\). Set \(\tr(Q,\zeta)=A(+\infty)\). The quantity \(CA+DB\) is constant and equals \(\tr\).

\begin{lemma}\label{lem:scat}
For \(Q\in L^2\), \(\tr(Q,\zeta)\) extends continuously from smooth compactly supported potentials and is analytic in the open upper half-plane. For \(\zeta\) in a compact subset \(K\) of that half-plane, it is Lipschitz in \(H^{-1}\) distance on each bounded \(L^2\) ball. At a smooth compactly supported potential its real differential is
\begin{equation}\label{eq:diff}
 d\tr(Q,\zeta)[h_2]=\int_{\R}(CBh_2-DA\ov{h_2})\dd X .
\end{equation}
On such a ball,
\begin{equation}\label{eq:dualscat}
 |d\tr[h_2]|\le C_K\norm{h_2}_{H^{-1}},\qquad
 |d\tr[h_2]|\le2\norm{h_2}_1 .
\end{equation}
The coefficient is constant along every \(L^2\) solution of the focusing equation in \eqref{eq:standard}.
\end{lemma}
\begin{proof}
From \eqref{eq:columns},
\[
 (|A|^2+|B|^2)'=-4\eta|B|^2,\qquad
 (|C|^2+|D|^2)'=4\eta|D|^2 .
\]
Each entry has modulus at most one and \(\norm B_2,\norm D_2\le (4\eta)^{-1/2}\). All first derivatives are bounded in \(L^2\) in terms of \(K\) and \(\norm Q_2\). In particular \(CB,DA\) have bounded \(H^1\) norm. Variation of the incoming column followed by pairing with the dual row gives \eqref{eq:diff}. The same calculation with the incoming column for \(Q_1\) and the row for \(Q_2\) gives the exact difference formula with \(h_2=Q_1-Q_2\) and these mixed entries. Thus the bounds \eqref{eq:dualscat} hold also for finite differences. The ordinary differential equations give analyticity for the compactly supported case, and local uniform convergence gives analyticity on passage to \(L^2\).

To verify conservation, use the time matrix
\[
 \mathsf V=-2\ii\zeta^2 J+2\zeta V_Q+\ii J(\D_X V_Q-V_Q^2).
\]
The curvature \(\D_s\mathsf U-\D_X\mathsf V+[\mathsf U,\mathsf V]\) equals
\(\D_s V_Q-\ii J\D_X^2 V_Q+2\ii J V_Q^3\). It vanishes in the direction \(Q_s=\ii(Q_{XX}+2|Q|^2Q)\). In that direction the integrand of \eqref{eq:diff} equals \(\D_X(\ell_\ast\mathsf V\Psi)\), with limits \(-2\ii\zeta^2\tr\) at both ends. Consequently the differential annihilates the unforced vector field. For a smooth compactly supported path \(Q(s)\), absolutely continuous in \(L^2\) with common compact support on a finite interval, we obtain
\begin{equation}\label{eq:forced}
 \frac{\dd}{\dd s}\tr(Q(s),\zeta)=
 d\tr(Q(s),\zeta)[Q_s-\ii(Q_{XX}+2|Q|^2Q)] .
\end{equation}
The differential along such paths follows also from the mixed difference formula and continuous dependence of the two columns on the finite support interval. For a Schwartz solution, apply \eqref{eq:forced} to expanding spatial cutoffs. The resulting errors tend to zero in \(L^1_sL^2_X\) on fixed time intervals. Smooth approximation and the \(L^2\) flow from Section~\ref{sec:critical} give the asserted conservation.
\end{proof}

For later use write \(G_1=CB\), \(G_2=DA\), \(J_0=DB-CA\). The product rules in \eqref{eq:columns} give
\begin{equation}\label{eq:grad}
 G_1'=\ov Q J_0+2\ii\zeta G_1,\qquad
 G_2'=QJ_0-2\ii\zeta G_2,\qquad
 J_0'=-2QG_1-2\ov QG_2 .
\end{equation}
In addition, the one-sided exponential integral formulas for \(B,D\) imply
\begin{equation}\label{eq:gradpoint}
 |G_j|+|G_j'|\le C_K(|Q|+\ep^{-c_K|\cdot|}*|Q|),\qquad |G_j|\le1 .
\end{equation}

\subsection{A zero for the emitted profile}
\begin{proposition}\label{prop:zeros}
The function \(\tr(Q_{\rm in},\cdot)\) has infinitely many zeros in \(\im\zeta>0\) accumulating at zero. In particular there is a closed disk \(\mathcal K\) contained in that half-plane on whose boundary \(|\tr(Q_{\rm in},\cdot)|\) is bounded away from zero and whose interior contains a zero.
\end{proposition}
\begin{proof}
On \(X<1\) the incoming solution of \eqref{eq:ZS} has only a first component. For \(X>1\) put \(\Psi=\diag(X^{\ii h_\ast},X^{-\ii h_\ast})(u_1,w)^{\mathsf t}\) and \(\sigma_\ast=\sqrt{\nu^2+h_\ast^2}\). The system becomes
\[
 u_1'=-\ii(\zeta+h_\ast/X)u_1+\nu w/X,\qquad
 w'=-\nu u_1/X+\ii(\zeta+h_\ast/X)w.
\]
Eliminating \(u_1\) gives
\begin{equation}\label{eq:whittaker}
 w''+X^{-1}w'+\left(\zeta^2+(2h_\ast-\ii)\zeta/X+\sigma_\ast^2/X^2\right)w=0 .
\end{equation}
With \(z=-2\ii\zeta\), the right half-plane \(\re z>0\) corresponds to \(\im\zeta>0\).
By the Whittaker equation and its large-argument asymptotics \cite[13.14.1, 13.19.3]{DLMF}, a decaying solution is
\[
 w=X^{-1/2}W_{1/2+\ii h_\ast,\ii\sigma_\ast}(zX),\qquad
 u_1=\frac X\nu\big(\ii(\zeta+h_\ast/X)w-w'\big).
\]
Differentiation of the asymptotic formula on closed interior sectors is justified by analyticity and the Cauchy formula. Both components decay exponentially. The matching condition at \(X=1\) is
\begin{equation}\label{eq:zero}
 W_{1/2+\ii h_\ast,\ii\sigma_\ast}(z)=0 .
\end{equation}
At such a point \(u_1(1)\ne0\) by uniqueness for the first-order system. Normalize the right solution so that \(\Psi_1(1)=\ep^{-\ii\zeta}\). For the truncated potential \(Q_{\rm in}\ind_{\{X<L_1\}}\), \(L_1>1\), the coefficient equals \(\ep^{\ii\zeta L_1}\Psi_1(L_1)\). On a finite support interval the same definition applies to piecewise smooth potentials by \(L^1\) approximation of the coefficients. This expression tends to zero, and the potentials converge in \(L^2\). Lemma~\ref{lem:scat} proves that each solution of \eqref{eq:zero} in \(\re z>0\) gives a transmission zero. This argument avoids any integrability assumption on the full tail.

For brevity write \(\sigma=\sigma_\ast\), \(h'=h_\ast\) in the remainder of the proof. The connection formula and expansion at the origin \cite[13.14.33, 13.14.2]{DLMF} give, in closed subsectors of \(\re z>0\),
\begin{align*}
 z^{-1/2}W_{1/2+\ii h',\ii\sigma}(z)
 &= A_\ast z^{\ii\sigma}(1+O(z))+B_\ast z^{-\ii\sigma}(1+O(z)),\\
 A_\ast&=\frac{\Gamma(-2\ii\sigma)}{\Gamma(-\ii(\sigma+h'))},
 \qquad B_\ast=\frac{\Gamma(2\ii\sigma)}{\Gamma(\ii(\sigma-h'))}.
\end{align*}
The principal powers solve the leading zero equation \(z^{2\ii\sigma}=-B_\ast/A_\ast\) at argument
\(\theta_\ast=\log|A_\ast/B_\ast|/(2\sigma)\).
By \(|\Gamma(\ii x)|^2=\pi/(x\sinh(\pi x))\) \cite[5.4.3]{DLMF},
\[
 \log|A_\ast/B_\ast|=
 \pi h'+\frac12\log\frac{\sigma+h'}{\sigma-h'}
 +\frac12\log\frac{1-\ep^{-2\pi(\sigma+h')}}{1-\ep^{-2\pi(\sigma-h')}} .
\]
From \eqref{eq:strict}, \(\sigma+h'<30\) and
\(\sigma-h'=\nu^2/(\sigma+h')>1\). The last two terms sum to at most \(\frac12\log(30/(1-\ep^{-2\pi}))<1.71<\pi(\sigma-h')\). Hence \(0<\theta_\ast<\pi/2\).

In the variable \(\xi_0=\log z\) the zeros of the leading exponential sum are simple, spaced by \(\pi/\sigma\) along the line \(\im\xi_0=\theta_\ast\). Use circles of fixed radius smaller than both half this spacing and the distance to the boundary of \(|\im\xi_0|<\pi/2\). The leading sum has a uniform positive modulus lower bound on the circles, since translation by one spacing only changes its sign. The remainder is \(O(\ep^{\re\xi_0})\) there. Rouch\'e's theorem gives a zero inside each circle sufficiently far to the left. Finally the coefficient is analytic and nonzero for sufficiently large imaginary part, by \eqref{eq:trace} below, so an isolating disk exists.
\end{proof}

\subsection{Two estimates on the mass}
\begin{lemma}\label{lem:mass}
For \(Q\in L^2\) and \(H_1>0\),
\begin{equation}\label{eq:trace}
 2H_1|1-\tr(Q,\ii H_1)|\le\norm Q_2^2,\qquad
 \lim_{H_1\to\infty}2H_1(1-\tr(Q,\ii H_1))=\norm Q_2^2.
\end{equation}
If \(Q\) is smooth with compact support and \(\tr(Q,\zeta)=0\) with \(\im\zeta\ge\eta_0>0\), then
\begin{equation}\label{eq:level}
 \int_{|Q|>\eta_0/2}|Q|^2\dd X\ge \eta_0/4,\qquad
 \norm Q_\infty\ge\eta_0.
\end{equation}
\end{lemma}
\begin{proof}
For a smooth compactly supported potential, integration in \eqref{eq:columns} gives
\[
 1-\tr(Q,\ii H_1)
 =\int Q(X)\int_{-\infty}^X\ep^{-2H_1(X-Z)}
                          \ov{Q(Z)}A(Z)\dd Z\dd X .
\]
The same formula truncated at any \(X\) gives
\(\norm{A-1}_\infty\le\norm Q_2^2/(2H_1)\) because \(|A|\le1\). Replacing \(A\) by \(1\) in the displayed identity costs at most \(\norm Q_2^4/(2H_1)\) after multiplication by \(2H_1\). The resulting kernel is a one-sided approximate identity in \(L^2\). These estimates pass to \(L^2\) by density, proving \eqref{eq:trace}.

At a zero, the incoming column of \eqref{eq:ZS} is square integrable at both ends. Let \(\mathsf R_\zeta=(\D_X+\ii\zeta J)^{-1}\). The diagonal kernels are \(-\ind_{\{X<0\}}\ep^{-\ii\zeta X}\) and \(\ind_{\{X>0\}}\ep^{\ii\zeta X}\), respectively. Thus
\[
 \norm{\mathsf R_\zeta}_{2\to2}\le1/\eta,\qquad
 \norm{V_Q\mathsf R_\zeta}_{\HS}^2=\norm Q_2^2/\eta,\quad \eta=\im\zeta.
\]
The vector \(V_Q\Psi\) is nonzero and fixed by \(V_Q\mathsf R_\zeta\). The operator norm is at least one, so \(\norm Q_\infty\ge\eta\). The part with \(|Q|\le\eta_0/2\) costs at most \(1/2\) in operator norm. Using the Hilbert--Schmidt bound for the remainder proves the first inequality in \eqref{eq:level}.
\end{proof}

\subsection{A shorter obstruction on bounded slow-time intervals}
The critical limit alone, together with Proposition~\ref{prop:zeros}, suffices to exclude a common \(t^{-1/2}\) constant. We record this shorter consequence to separate it from the longer time estimate.

\begin{corollary}\label{cor:short}
For the pure data \eqref{eq:data} there is \(c_\ast'>0\) independent of \(\tau>0\) such that
\[
 \liminf_{\e\downarrow0}\e^{-2}
             \norm{r(\tau\e^{-4})}_\infty\ge c_\ast'
 \qquad\text{for every fixed }\tau>0 .
\]
In particular \(\lim_{\e\downarrow0}\sup_{t\ge1}\sqrt t\,\norm{r(t)}_\infty=+\infty\).
\end{corollary}
\begin{proof}
Set \(\eta_0=\min_{\mathcal K}\im\zeta\). The coefficient of \(\Ts a(\tau)\) is the initial one. Approximate \(\Ts a(\tau)\) by smooth compactly supported potentials in \(L^2\). By Lemma~\ref{lem:scat} and Rouch\'e's theorem the approximations have a zero in \(\mathcal K\), hence \eqref{eq:level} holds for them. If the limiting potential had modulus at most \(\eta_0/4\) almost everywhere, the \(L^2\) distance to each such approximation would be at least \(\sqrt{\eta_0}/4\), a contradiction. Thus \(\norm{a(\tau)}_\infty\ge\rho_0\eta_0/24\).

At \(t=\tau/\mu^2\), Proposition~\ref{prop:critical} gives on every bounded \(y\)-interval
\[
 \mu^{-1}\ep^{-\ii\theta}r(t,vt+y/\mu)
   =a(\tau,y)+\ep^{-2\ii\theta}\ov{a(\tau,y)}+o_{L^2_{\loc}}(1).
\]
The left-moving packet is a translated \(L^2\) tail because its center is \(2v\tau/\mu\) envelope units away. The conjugate term tends to zero against every smooth compactly supported test function, by the Riemann--Lebesgue lemma. Testing and taking the supremum over tests of \(L^1\) norm one proves the lower bound. Multiplying by \(\sqrt\tau\) and then taking arbitrarily large fixed \(\tau\) proves the last assertion.
\end{proof}

\section{The exact half-wave in a moving tube}\label{sec:wave}

Throughout Sections~\ref{sec:wave}--\ref{sec:readout} we fix the data
direction \((\alpha_0,h)\) of Theorem~\ref{th:sample}, allowing \(h=0\).
The convergence in \eqref{eq:alpha} and \eqref{eq:start} is for each
fixed \(h\).

For the rest of the proof fix \(R,N\) as in \eqref{eq:choices}. Thus \(1\ll R\ll N\), \(\mu N\to0\), and \(\mu R\to0\). Let \(\chi\) be real, smooth, even, between zero and one, equal to one on \([-1,1]\) and supported in \([-2,2]\). All frequency cutoffs from now on use the ordinary Fourier transform, with \(D_x=-\ii\D_x\). Define
\begin{equation}\label{eq:half}
 \begin{aligned}
 F&=(W-\ii\om(D_x)^{-1}\Pi)/2,&
 \rightp&=\chi\big((D_x+\ko)/(\mu N)\big),\\
 f_\mu(\tau,y)&=\mu^{-1}\ep^{-\ii\theta}F(t,x),&
 U&=\chi(D_y/N)f_\mu=\mu^{-1}\ep^{-\ii\theta}\rightp F .
 \end{aligned}
\end{equation}
Set \(\Ll(F_1,F_2)=(F_1-\ii\om(D_x)^{-1} F_2)/2\).
Equation \eqref{eq:zeq} becomes the exact identity
\begin{equation}\label{eq:F}
 \begin{aligned}
 (\D_t-\ii\om(D_x))F&=\Ll D_L+\Ll D_G,\\
 D_L&=R_{\loc}+(0,-VW-gq^2),&
 D_G&=\NF(r,\rho)+R_4 .
 \end{aligned}
\end{equation}
The pair \(D_L\) is odd. In every slow interval \(I\subset[1,\infty)\) of length at most one let \(J=\mu^{-2}I\). By \eqref{eq:kmm}, \eqref{eq:quadsmall}, \eqref{eq:Rbounds} and \eqref{eq:window},
\begin{align}
 \norm{D_L}_{L^2(\R;E_\beta)}+\norm{D_L}_{L^\infty(\R;E_\beta)}&\lesssim\e,
 &\norm F_{L^\infty_t H^1_x}&\lesssim\e,\nonumber\\
 \norm{D_G}_{L^1_J E}&\lesssim\e,
 &\norm{R_4}_{L^1_J E}&\lesssim\e^3 .\label{eq:force}
\end{align}
For instance \(\int_J\norm r_\infty^2\dd t\lesssim |J|^{1/2}\e^2\lesssim1\) and \(\e\int_J\norm r_\infty^3\dd t\lesssim\e^4|J|^{1/4}\).

\begin{lemma}\label{lem:smooth}
Uniformly on the slow intervals \(I\) above,
\begin{equation}\label{eq:unorm}
 \norm U_{L^\infty_I L^2_y}+\norm U_{L^4_I L^\infty_y}
 +\norm{\mu^{-1}r(t,vt+y/\mu)}_{L^4_I L^\infty_y}\lesssim1.
\end{equation}
The \(L^4 L^\infty\) bound for \(U\) also holds with the factors \(\om(D_x)\) or \(D_x\) applied to \(\rightp F\) inside \eqref{eq:half}, and with the cutoff width reduced by any fixed factor.

Suppose \(1\le D\le C/\mu\). Let \(H_D\) be a smooth bounded multiplier supported on \(|k+\ko|\ge c_2\mu D\), with derivatives bounded by \(C_j(\mu D)^{-j}\) on a fixed bounded frequency region and by \(C_j|k|^{-j}\) for large \(|k|\). For \(m(k)=1,\ii k,\om(k)\) and fixed \(C_1>0\),
\begin{equation}\label{eq:travelling}
 \sqrt\mu\,\norm{H_D(D_x)m(D_x)F}_{L^2(t\in J,\ |x-vt|\le C_1R/\mu)}
 \lesssim \sqrt{R/D}.
\end{equation}
Consequently, for any fixed \(C_1\),
\begin{equation}\label{eq:deriv}
 \norm{\D_y U}_{L^2(I\times\{|y|\le C_1R\})}\lesssim\sqrt{RN}.
\end{equation}
\end{lemma}
\begin{proof}
Write \(S_0(t)=\ep^{\ii t\om(D_x)}\). Before imposing a frequency restriction we have, for every subinterval \(J_1\subset J\),
\begin{equation}\label{eq:dualfree}
 \left\|\int_{J_1} S_0(-s)\Ll D_L(s)\dd s\right\|_{H^1}
 \lesssim\norm{D_L}_{L^2(J_1;E_\beta)} .
\end{equation}
Indeed, the oddness of each input replaces the spatial exponential in the Fourier pairing by a sine at low frequencies. The resulting \(|k|\) factor controls the threshold Jacobian as in \eqref{eq:dual}. For high frequencies transfer one derivative to the first input and use \(\om^{-1}\) for the second. Applying the free homogeneous \(L^4 L^\infty\) estimate on a fixed neighborhood of \(-\ko\), with the dyadic time restriction of Lemma~\ref{lem:lin}, gives \(O(\e)\) for the \(L^4_J L^\infty_x\) norm of this part of \(F\). The moving cutoff \(\rightp\) and the indicated factors have uniformly bounded \(L^1\) kernels there. The change of variables in \eqref{eq:scales} proves \eqref{eq:unorm}. The \(L^2_y\) norm after demodulation is \(\mu^{-1/2}\) times the physical \(L^2_x\) norm.

For a free solution at fixed \(z=x-vt\), the temporal phase is \(\om(k)+vk\). Its derivative in \(k\) has modulus at least \(c\min(1,|k+\ko|)\). Split at \(-\ko\), change variables on each branch and apply Plancherel in \(t\). The squared time integral on the line is bounded by \(C(\mu D)^{-1}\) times the squared \(H^1\) norm of the initial wave. Integrating over \(|z|\le C_1R/\mu\) gives operator norm at most \(C\mu^{-1}\sqrt{R/D}\) before multiplication by \(\sqrt\mu\). This proves \eqref{eq:travelling} for the homogeneous part and, by Minkowski, for the \(D_G\) term.

For the retarded \(D_L\) term a time restriction argument at equal \(L^2\) exponents would lose a logarithm. Instead use a fixed partition of unity subordinate to
\(k\le-\ko/4\) and \(k\ge-\ko/2\). On the first piece complete the integral to all of \(J\) and subtract the integral over \(s>t\). The completed integral is bounded by \eqref{eq:dualfree} and the free estimate, since the multiplier can be applied after \eqref{eq:dualfree}. On the second piece retain \(s<t\).

Both remaining kernels are nonstationary. In the tube \(x=vt+O(R/\mu)\), \(t\ge\mu^{-2}\). For the input point \(x'\) restrict to \(|x'|\le vt/8\). The phase is
\[
 \Phi_0=(x-x')k+(t-s)\om(k).
\]
On the first piece with \(s>t\), \(\om'<0\) uniformly away from zero and \(\D_k\Phi_0\gtrsim t\). On the second with \(s<t\), \(\om'\ge-1/\sqrt3\) and \(7v/8>1/\sqrt3\), giving the same lower bound. Higher phase derivatives are bounded by \(C_jt\), since \(|t-s|\le\mu^{-2}\le t\). Transfer \(1+\D_x\) to the first input before the spatial split, leaving the symbol \(m(k)/(1+\ii k)\). The second has \(m(k)/\om(k)\). Both have order zero.

Repeated integration by parts on bounded frequencies gives a kernel bound \(C_j(\mu Dt)^{-j}\). On a sufficiently high dyadic band \(|k|\sim P\), rescale \(k\) by \(P\) to get \(C_j P(Pt)^{-j}\), summable for \(j>1\). The inputs just described have \(L^1_J L^1_x\) norm \(O(\mu^{-1}\e)\) by \eqref{eq:force}. The square root of the tube volume multiplied by \(\sqrt\mu\) is \(O(\sqrt R/\mu)\). Since \(\mu Dt\ge\mu^{-1}\), sufficiently many integrations by parts make the result smaller than any prescribed power of \(\mu\). The input tail is bounded by the global zero-order \(L^2\) estimate with the exponential weight, since \(|x'|>vt/8\) there. This proves \eqref{eq:travelling}.

The left side of \eqref{eq:travelling} is the \(L^2_{\tau,y}\) norm of the physical output multiplied by \(\mu^{-1}\ep^{-\ii\theta}\) in the scaled tube. For \(|\xi|\le2R\) the \(y\)-derivative costs \(O(R)\) by the energy bound. On each dyadic envelope band \(|\xi|\sim D\), \(R\lesssim D\le2N\), include \(\xi/D\) in the multiplier in \eqref{eq:travelling}, with \(\xi=(k+\ko)/\mu\). This costs \(C\sqrt{RD}\) per band. Geometric summation proves \eqref{eq:deriv}.
\end{proof}

\begin{lemma}\label{lem:start}
Let \(0\le\psi_d\le1\) equal one on \(|y|\le d\) and vanish for \(|y|\ge d+1\), with \(R\le d\le2R\). Under the assumptions of Theorem~\ref{th:sample},
\begin{equation}\label{eq:start}
 \sup_{R\le d\le2R}\norm{\psi_d U(1)-a(1)}_{L^2_y}\longrightarrow0 .
\end{equation}
\end{lemma}
\begin{proof}
Proposition~\ref{prop:critical} at \(t=\mu^{-2}\) gives an error \(o(\e)\) in the physical triple. Indeed that time lies in the interval in \eqref{eq:critical} for every fixed \(M\) and small \(\e\). Equation \eqref{eq:quadsmall} changes the error by \(O(\e^2)\). After scaling, the error in \(L^2_y\) is \(o(1)\). For a fixed \(L^2\) envelope at either carrier, the multiplier \(\om^{-1}\) can be replaced by \(\Om^{-1}\) at \(o(1)\) cost in the scaled norm. Apply dominated convergence to its symbol at \(\pm\ko+\mu\xi\). The half-wave combination in \eqref{eq:half} selects the positive time carrier. The opposite spatial carrier contributes only a tail of a fixed \(L^2\) Fourier transform because \(\mu N\to0\). The desired carrier converges by \(N\to\infty\) and \(d\ge R\to\infty\).

For a Schwartz pair \(h\), the extra contribution of \(\e\ep^{t\Ai}h\) and its velocity at \(t=\mu^{-2}\) has size \(O_h(\e\mu)\) in \(L^\infty_x\), also after the smooth bounded-frequency multipliers. Its scaled local \(L^2_y\) norm is \(O_h(\e\sqrt R)=o(1)\). Approximate general fixed \(h\) in \(E\), using the uniform energy bound for the linear flow.
\end{proof}

\section{Reduction of the cubic forcing}\label{sec:cubic}

The linear symbol in the moving coordinates is
\begin{equation}\label{eq:p}
 p_\mu(\xi)=\frac{\om(-\ko+\mu\xi)-\Om+v\mu\xi}{\mu^2}.
\end{equation}
We retain the exact symbol until we differentiate the transmission coefficient. On an interval \(I\) as in Section~\ref{sec:wave}, put
\[
 \norm{e_0}_{\mathcal X(I)}
 =\inf_{e_0=e_1+e_2}
 \left(\norm{e_1}_{L^1_I H^{-1}_y}+\norm{e_2}_{L^1_I L^1_y}\right).
\]

\begin{proposition}\label{prop:cubic}
There is an envelope \(\wt U\), defined for all \(\tau\ge1\) and supported in \(|\xi|\le2N\) in Fourier space, such that
\begin{equation}\label{eq:correct}
 \norm{\wt U-U}_{L^\infty_\tau L^2_y}\lesssim\mu,\qquad
 \norm{\wt U-U}_{L^\infty_{\tau,y}}\lesssim\mu\sqrt N .
\end{equation}
It satisfies \eqref{eq:unorm}, \eqref{eq:deriv}, \eqref{eq:start} with \(U\) replaced by \(\wt U\), and
\begin{equation}\label{eq:enveq}
 \D_\tau\wt U=\ii p_\mu(D_y)\wt U-\ii c_3|\wt U|^2\wt U+e_\mu .
\end{equation}
For every smooth \(\psi\) supported on \(|y|\le3R\) with \(\norm{\psi}_{W^{1,\infty}}\le C_2\),
\begin{equation}\label{eq:envres}
 \norm{\psi e_\mu}_{\mathcal X(I)}
 \lesssim \e+N^{-1}+(R/N)^{3/4}+\mu\sqrt{RN}.
\end{equation}
The constants are uniform in \(I\) and \(\psi\).
\end{proposition}

\subsection{Localization and replacement of the variables}
For any physical function \(G\) define \([G]_\mu=\mu^{-1}G(t,vt+y/\mu)\) at \(t=\tau/\mu^2\). A physical source \(D\) in \eqref{eq:F} enters the envelope equation as \(\mu^{-3}\ep^{-\ii\theta}\rightp D\). In particular
\begin{equation}\label{eq:jac}
 \norm{\mu^{-3}D(t,vt+y/\mu)}_{L^1_I L^2_y}
 =\mu^{-1/2}\norm D_{L^1_J L^2_x}.
\end{equation}
A physical cubic in three components divided by \(\mu^3\) is the corresponding product of their bracketed versions. For a convolution, a physical shift \(z\) appears as the shift \(\mu z\) of the scaled argument.

The kernels of \(\rightp\) and \(\rightp\om^{-1}\) are bounded by
\(C_j\mu N(1+\mu N|x|)^{-j}\) for any \(j\). This follows by changing frequency to \((k+\ko)/(\mu N)\) on a fixed compact set. In \(y\) the absolute kernel bound is \(C_jN(1+N|y|)^{-j}\). Hence a source restricted to \(|y|>8R\) before projection contributes at most \(C_j(NR)^{-j}\) times its global scaled \(L^1 L^2\) or \(L^1 L^1\) norm inside \(|y|\le3R\). The original local source is centered at \(x=0\) while the output tube lies in \(x\ge c_4\mu^{-2}\). On \(|x'|\le vt/2\) the kernel tail costs \(C_j(\mu/N)^j\). On the complement use the weight in \eqref{eq:force}. As \(\norm{D_L}_{L^1_J E_\beta}\lesssim \mu^{-1}\e\), \eqref{eq:jac} bounds the projected local source inside the tube by any fixed power of \(\mu\). The \(R_4\) contribution is \(O(\mu)\) by \eqref{eq:force}.

We first replace \((r,\rho)\) by \((W,\Pi)\) in \eqref{eq:nonlin}. The scaled triples \([\mathcal V(r,\rho)]_\mu\), \([\mathcal V(W,\Pi)]_\mu\) are bounded in \(L^\infty_I L^2_y\) and differ there by \(O(\e)\). Both scaled positions are bounded in \(L^4_I L^\infty_y\), using \eqref{eq:unorm} and \(\norm{W-r}_\infty\lesssim\e^2\). Every cubic has at most one velocity or physical derivative input. In a difference term put the changed input and one other input in \(L^\infty_I L^2_y\), leaving a position in \(L^4_I L^\infty_y\). This is possible even when the difference is in a position slot. The kernels of \(T_0,\D_xT_0\) are integrable in both shifts, so the replacement costs \(O(\e)\) in \(L^1_I L^1_y\).

Let \(\NF^+\) denote \eqref{eq:nonlin} with both copies of \(b\) replaced by 6. For outputs \(|y|\le8R\) and physical shifts bounded by \(R/\mu\), the coefficient errors are exponentially small in \(\mu^{-2}\). Larger shifts use the exponential kernel tail. Contributions from the exterior of the enlarged tube use the projection estimate above. All required global cubic bounds follow from two scaled \(L^\infty L^2\) factors and one \(L^4L^\infty\) position. We can therefore analyze the translation-invariant expression \(\rightp\Ll\NF^+(W,\Pi)\). The frequency support calculations below are performed before any spatial cutoff.

\subsection{Two inputs outside a narrower band}
Write \(F_+=F,\ F_-=\ov F\). For \(\sigma=\pm1\) split \(F_\sigma\) with the low symbol
\[
 l_\sigma(k)=\chi((k+\sigma\ko)/(\mu N))
\]
and the inner symbol \(m_\sigma(k)=\chi(16(k+\sigma\ko)/(\mu N))\). The inner symbols vanish outside the radius \(\mu N/8\) and equal one up to radius \(\mu N/16\). Both splittings are made on the identities
\begin{equation}\label{eq:branches}
 W=F_++F_-,\qquad \Pi=\ii\om(D_x)(F_+-F_-),\qquad
 W_x=\D_x(F_++F_-).
\end{equation}
We refer to a position, velocity or derivative in one of the three input slots as \(X_j\). Its low and inner parts are \(L_j\) and \(M_j\), with both signs retained. Set \(H_j=X_j-L_j\).

For each trilinear map, the difference between the full and low expressions is its evaluation on the three triples
\[
 (H_1,X_2,X_3),\qquad(L_1,H_2,X_3),\qquad(L_1,L_2,H_3)
\]
summed together. In each triple split the other two inputs into \(M_j\) and their difference from \(M_j\). If one of those two differences occurs, there are at least two inputs outside the radius \(\mu N/16\) from their respective centers. Each has scaled \(L^2_{\tau,y}\) norm \(O(\sqrt{R/N})\) in \(|y|\le10R\) by \eqref{eq:travelling}, using conjugation for the negative branch. Each has global scaled \(L^\infty_I L^2_y\) norm \(O(1)\). Interpolation gives the local estimate
\begin{equation}\label{eq:interp}
 \norm{[X_{\rm out}]_\mu}_{L^{8/3}_I L^2(|y|\le10R)}
 \lesssim (R/N)^{3/8}
\end{equation}
for any of these differences or high inputs.

If a velocity or derivative lies outside the inner band, include it among the two factors in \eqref{eq:interp}. The remaining factor is either a real position combination or an inner velocity or derivative. Its \(L^4_I L^\infty_y\) bound follows from \eqref{eq:unorm}, \eqref{eq:quadsmall} and the bounded kernels on the low bands. In particular an unrestricted position minus its inner part is estimated as a difference of real positions. This avoids an \(L^\infty\) estimate on each unrestricted half-wave. Since \(3/8+3/8+1/4=1\), the resulting cost after scaling is \(C(R/N)^{3/4}\) in \(L^1_I L^1_y\) on the output tube. For shifted inputs restrict first to shifts of size \(R/\mu\) or smaller and enlarge the tube, then use the kernel tails as above.

\subsection{One high input and the temporal signs}
There remains exactly one \(H_j\) and two inner inputs. Label the high input as the third for the support calculation. Resolve all three time signs in \eqref{eq:branches} and write \(j=\sigma_1+\sigma_2\). Output in \(\rightp\) forces
\(k_3=(j-1)\ko+O(\mu N)\).
The physical detuning is
\begin{equation}\label{eq:phase}
 \Phi(k_1,k_2,k_3)=\sum_{\ell=1}^3\sigma_\ell\om(k_\ell)
                         -\om(k_1+k_2+k_3).
\end{equation}
The following table gives \(\Phi\) at the six central configurations.
\begin{center}
\begin{tabular}{@{}cccc@{}}
\toprule
\(j\) & \(k_3/\ko\) & \(\sigma_3=1\) & \(\sigma_3=-1\)\\
\midrule
\(2\)&\(1\)&\(2\Om\)&\(0\)\\
\(0\)&\(-1\)&\(0\)&\(-2\Om\)\\
\(-2\)&\(-3\)&\(\sqrt{76}-3\Om\)&\(-\sqrt{76}-3\Om\)\\
\bottomrule
\end{tabular}
\end{center}
In each zero case, \(k_3\) is near its own carrier, at distance at least \(\mu N\) because the high symbol vanishes closer to that carrier. The two inner offsets can compensate at most \(\mu N/4\). The demodulated output therefore has \(|\xi|\ge3N/4\). Its global scaled \(L^1_I L^2_y\) norm is \(O(1)\), by placing the high factor in \(L^\infty L^2\) and the inner factors in \(L^4L^\infty\). Taking \(H^{-1}_y\) before multiplication by \(\psi\) costs \(O(N^{-1})\), and this multiplication is bounded on \(H^{-1}\).

The four nonzero cases are separated from zero since \(3\sqrt{12}-\sqrt{76}>1\) and \(\mu N\to0\). We remove them by a cubic normal form in physical time. Denote their full sum in \(\rightp\Ll\NF^+(W,\Pi)\) by \(S_{\rm nr}\), including every ordering of the slots present in the expansion. Divide each trilinear symbol by \(\ii\Phi\) on its support and call the sum \(\bb\). Factor the single-input and output cutoffs out of each multiplier. For the remaining symbol insert fixed smooth compact cutoffs equal to one near the appropriate centers, with \(|\Phi|\) bounded below on their support. This is possible also in the high slot by the output restriction just proved. The remaining three-variable kernel is Schwartz. Its symbol includes the factors from \(\om,\D_x,T_0\) and the half-wave map at bounded frequencies.

All input and output cutoffs commute with the free dynamics. Consequently
\begin{equation}\label{eq:normal3}
 \norm{\bb(t)}_{H^1}\lesssim\e^3,\qquad
 (\D_t-\ii\om(D_x))\bb=S_{\rm nr}+E_G+E_L^\sharp .
\end{equation}
Each term in \(E_G,E_L^\sharp\) replaces one slot by the corresponding source in \eqref{eq:F} or its conjugate. For the norm bound use the \(H^1\) algebra in one dimension and the uniform kernel integrals. The same argument and \eqref{eq:force} give
\(\norm{E_G}_{L^1_J H^1}\lesssim\e^3\), which costs \(O(\mu)\) by \eqref{eq:jac}.

For \(E_L^\sharp\) place a fixed compact frequency cutoff together with \(\Ll\) on the source slot, using the fixed center restriction. The composed kernel, including all varying cutoffs, has uniformly bounded moments with weights \((1+\mu N|z_j|)^m\) for each shift \(z_j\) and every fixed integer \(m\). Indeed the varying kernels are rescalings of Schwartz kernels, or the identity minus such kernels. Convolution preserves the weighted bounds by submultiplicativity, including the common shift from the output projection. If the local input lies in \(|x'|\le vt/2\) and the output lies in \(|y|\le3R\), the total shift in this slot has size \(\gtrsim\mu^{-2}\). Its weighted kernel bound gains \(C_m(\mu/N)^m\). The other two inputs have \(H^1\) norm \(O(\e)\), and the far part of the local input has exponential decay in \(L^2\) by \eqref{eq:force}. The integration over \(J\) and the scaling in \eqref{eq:jac} cost only fixed powers of \(\mu^{-1}\). Hence the scaled tube contribution of \(E_L^\sharp\) is smaller than any fixed power of \(\mu\).

Define globally in time
\begin{equation}\label{eq:Ucorrect}
 \wt U=\mu^{-1}\ep^{-\ii\theta}(\rightp F-\bb).
\end{equation}
By \eqref{eq:normal3} its difference from \(U\) in \(L^\infty L^2_y\) is \(O(\mu)\). The bandwidth gives the supremum estimate in \eqref{eq:correct} and an \(O(\mu N)\) bound on the \(L^\infty L^2_y\) norm of the derivative difference. These imply all the stated a priori estimates on \(\wt U\). Since \eqref{eq:normal3} subtracts the full free operator, the exact symbol \(p_\mu\) acts on \(\wt U\).

\subsection{The low cubic term}
\begin{proof}[Completion of the proof of Proposition~\ref{prop:cubic}]
The low variables in \eqref{eq:branches} are generated by \(\mu\ep^{\ii\theta}U\) and its conjugate. For a physical kernel shift \(z\), replacing the shifted envelope by the unshifted one costs
\[
 \norm{U(\tau,y-\mu z)-U(\tau,y)}_{L^2(I\times\{|y|\le8R\})}
 \lesssim\mu|z|\sqrt{RN}
 \qquad (|\mu z|\le R)
\]
by \eqref{eq:deriv}. The kernel tail treats the complementary shifts. Replacing an input spatial derivative by its carrier multiplier has the same bound without \(|z|\). For a velocity input, the symbol \(\om(-\ko+\mu\xi)-\Om\) is \(\mu\xi\) times a smooth bounded function of \(\mu\xi\). The dyadic proof of \eqref{eq:deriv}, with that extra multiplier, gives the identical estimate. Reflection and conjugation apply to the other sign. Place one difference in local \(L^2_{\tau,y}\) and two factors in \(L^4_I L^\infty_y\). Integrating against the first absolute moment of the kernels gives a local \(L^1_I L^2_y\) cost \(O(\mu\sqrt{RN})\). The global bounds for the tails are those of Section~\ref{sec:wave}. For the output factor \(\om^{-1}\), the symbol difference on \(|\xi|\le2N\) divided by \(\br\xi\) is bounded by \(C\mu\), so it costs \(O(\mu)\) in the global \(L^1_IH^{-1}_y\) norm.

After freezing, the cubic harmonics at \(-1\) and \(\pm3\) are removed by the output projection, since their centers are separated from \(-\ko\) and their physical half-widths are at most \(6\mu N\). The first harmonic is
\[
 \tfrac12(n_{1,1}-\ii n_{2,1}/\Om)
  =-\ii c_3|U|^2U
\]
with \(A_1=U\) in \eqref{eq:resonant}. Removing \(\chi(D_y/N)\) on this output costs \(C/N\) in \(L^1_I H^{-1}\), since \(|U|^2U\) is bounded in \(L^1_I L^2\). Finally \eqref{eq:correct} and the \(L^4L^\infty\) bounds allow the replacement of \(|U|^2U\) by \(|\wt U|^2\wt U\) at \(O(\mu)\) cost in \(L^1_I L^2\). Differentiating \eqref{eq:Ucorrect} at fixed \(y\) gives exactly \eqref{eq:p} for the free symbol. Combining all the errors proves \eqref{eq:envres}.
\end{proof}

\section{Variation of the transmission coefficient}\label{sec:variation}

Choose a smooth \(\Theta\) with values in \([0,\pi/2]\), equal to zero on \((-\infty,0]\) and to \(\pi/2\) on \([1,\infty)\). For \(d\in[R,2R]\) set
\[
 \psi_d(y)=\cos\Theta(|y|-d),\qquad
 Y_d(\tau,y)=\psi_d(y)\wt U(\tau,y),\qquad
 Q_d=\Ts Y_d .
\]
Here \(Y_d\) is a truncated envelope, while \(Y\) without a subscript is the discrete eigenfunction. We measure the complex number
\(\tr(Q_d,\zeta)\) for \(\zeta\) in a fixed compact subset \(K\) of the open upper half-plane.

\begin{proposition}\label{prop:var}
For any \(T\ge1\) there is one \(d\in[R,2R]\) such that
\begin{align}
 &\sup_{\substack{1\le\tau\le T\\\zeta\in K}}
 \big|\tr(Q_d(\tau),\zeta)-\tr(Q_d(1),\zeta)\big|\nonumber\\
 &\hspace{12mm}\le C_K(1+T)
 \left(\e+N^{-1}+(R/N)^{3/4}+\mu\sqrt{RN}+R^{-1}\right).\label{eq:var}
\end{align}
The same radius works for all times and all spectral parameters in the stated sets.
\end{proposition}

For fixed \(\e\) the truncated envelope is spatially smooth with common compact support and is absolutely continuous in \(L^2\) on every finite time interval, by the bandwidth and \eqref{eq:F}, \eqref{eq:normal3}. Thus \eqref{eq:forced} applies after the fixed change of scale. We work with \(\tau\) as time argument below, absorbing the constant \(ds/d\tau\). In the equation for \(Y_d\) the term \(\psi_d e_\mu\) contributes at most the bound \eqref{eq:envres} on a unit interval by \eqref{eq:dualscat}. We treat the remaining two errors separately.

\subsection{Joint variation of the linear dispersive error}
Write \(w=\Ts\wt U\), \(\psi(X)=\psi_d((1-X)/\rho_0)\), so \(Q_d=\psi w\). The variable \(w\) has bandwidth \(O(N)\), bounded \(L^\infty_I L^2_X\) and \(L^4_I L^\infty_X\) norms, and
\begin{equation}\label{eq:wd}
 \norm{\D_X w}_{L^2(I\times\{|X-1|\le C_5 R\})}\lesssim\sqrt{RN}
\end{equation}
for every fixed \(C_5>0\). These follow from Proposition~\ref{prop:cubic}. The free error in the \(\tau\) derivative has the form
\[
 h_2=\ii\psi p(D_X)w,\qquad p(\xi)=-p_\mu(\rho_0\xi)+D_0\rho_0^2\xi^2 .
\]
The reflection and conjugation both reverse frequency, giving the positive argument \(\rho_0\xi\) in \(p_\mu\). The conjugation reverses the sign of \(\ii\). On the bandwidth the symbol \(p\) is real and equals \(\mu\xi^3\) times a smooth bounded function of \(\mu\xi\). Let \(D_X=-\ii\D_X\). Insert an even smooth cutoff at a sufficiently large fixed multiple of \(N\) in the following symbol, identically one on the bandwidth of \(w,\ov w\),
\begin{equation}\label{eq:t}
 t_N(\xi)=p(\xi)/\xi=\mu\xi^2 b_N(\xi),\qquad
 t_N(D_X)=\mu D_X b_N(D_X)D_X .
\end{equation}
The quotient extends smoothly through zero. The kernel \(K_N\) of \(b_N(D_X)\) satisfies
\[
 |K_N(z)|\le C_j N(1+N|z|)^{-j},\qquad
 \int |z|\,|K_N(z)|\dd z\lesssim1/N .
\]
Indeed all derivatives of \(b_N(N\cdot)\) are uniformly bounded on a fixed support because \(\mu N\to0\).

We have \(h_2=\psi\D_X t_N(D_X)w\) and
\(\ov{h_2}=\psi\D_X t_N(-D_X)\ov w\). Integrate by parts in \eqref{eq:diff} and apply \eqref{eq:grad} with \(Q=Q_d\). The terms with coefficients \(\psi'G_j\) or \(\psi G_j\) cost \(C_K\mu\sqrt{RN}\) in absolute time integral over a unit interval. In fact their coefficients have bounded \(H^1\) norm and support in \(|X-1|\le C R\). Move one derivative from \eqref{eq:t} onto the coefficient and estimate the other with \eqref{eq:wd}. The kernel from outside a fixed larger tube has arbitrarily small tail \(O_j((NR)^{-j})\), and \(\norm{D_Xw}_2\lesssim N\) globally.

For the terms in \eqref{eq:grad} containing the potential, put \(H_0=\psi^2 J_0\). Their sum is exactly
\begin{align}
 \int H_0\big(w\,t_N(-D_X)\ov w-\ov w\,t_N(D_X)w\big)\dd X
  =\int\ov w\,[t_N(D_X),H_0]w\dd X .\label{eq:joint}
\end{align}
This uses transposition under the bilinear integral. In particular \(H_0\) is not conjugated. Equation \eqref{eq:grad} and the fixed transition width give \(\norm{H_0'}_2\lesssim_K1\). Suppressing the argument \(D_X\) of \(b_N\), expand
\begin{equation}\label{eq:comm}
 [t_N(D_X),H_0]=\mu\big([D_X,H_0]b_N D_X+
 D_X[b_N,H_0]D_X+D_X b_N[D_X,H_0]\big).
\end{equation}
For the first and last terms use \(\norm w_\infty\norm{H_0'}_2\) and the local \(L^2\) norm of \(D_Xw\), moving the left derivative in the last term onto \(\ov w\). For the middle term move the first derivative onto \(\ov w\) and apply
\begin{align*}
 \norm{[b_N,H_0]D_X w}_2
 &\le\norm{D_X w}_\infty\norm{H_0'}_2\int |z||K_N(z)|\dd z
 \lesssim_K\norm w_\infty .
\end{align*}
Here the translation difference of \(H_0\) costs \(|z|\norm{H_0'}_2\), and Bernstein's inequality bounds \(\norm{D_X w}_\infty\) by \(CN\norm w_\infty\). The left derivative needs only a local \(L^2\) norm, because outside an enlarged tube the commutator reduces to the tail of \(b_N(H_0D_Xw)\). This tail is \(O_j((NR)^{-j}N)\) in \(L^2\). Integrating in time using \eqref{eq:wd} and \(L^4_I L^\infty_X\), \eqref{eq:joint} costs \(C_K\mu\sqrt{RN}\) per unit interval. This estimate applies to the combined differential. Estimating the unpaired cubic Taylor remainder in \(H^{-1}\) would cost up to \(C\mu N^2\).

\subsection{A common spatial cutoff}
\begin{proof}[Completion of the proof of Proposition~\ref{prop:var}]
In the original envelope variables we use the residual
\[
 \mathcal R(Y)=\ii\D_\tau Y-D_0\D_y^2Y-c_3|Y|^2Y .
\]
For \(Y_d=\psi_d\wt U\), the cutoff contribution
\(\mathcal R(Y_d)-\psi_d\mathcal R(\wt U)\) equals
\begin{equation}\label{eq:boundary}
 -D_0(2\psi_d'\D_y\wt U+\psi_d''\wt U)
        +c_3(\psi_d-\psi_d^3)|\wt U|^2\wt U .
\end{equation}
Write \(B\) for the expression in \eqref{eq:boundary}, supported on
\(S_d=\{d\le |y|\le d+1\}\). Its contribution to \(\D_\tau Y_d\)
is \(-\ii B\). We then apply the real-linear map \(\Ts\) to get
\(\Ts(-\ii B)=\ii\Ts(B)\), since \(\Ts\) includes complex conjugation.
The coefficients in the real-linear differential after the fixed change \(\Ts\), including the factor from the time derivative, obey a bound independent of \(d,\zeta\). Indeed \eqref{eq:gradpoint} bounds their moduli and their first derivatives by
\[
 H_{\wt U}=C_K\big(|\wt U|+\ep^{-c_K|\cdot|}*|\wt U|\big),
 \qquad \norm{H_{\wt U}}_2\lesssim_K\norm{\wt U}_2 ,
\]
since \(|\psi_d\wt U|\le|\wt U|\). Their moduli alone are also bounded by \(C_K\). Rewrite the derivative expression in \eqref{eq:boundary} as
\(2\D_y(\psi_d'\wt U)-\psi_d''\wt U\) and integrate by parts against these coefficients. The absolute contribution to the spectral derivative is bounded by
\[
 B_d(\tau)=C_K\int_{S_d}\big(|\wt U|H_{\wt U}+|\wt U|^3\big)\dd y .
\]
For each \(y\), the set of radii \(d\) for which \(y\in S_d\) has length at most one. Hence
\begin{align}
 \frac1R\int_R^{2R}\int_1^T B_d(\tau)\dd\tau\dd d
 &\lesssim_K\frac1R\int_1^T(1+\norm{\wt U}_\infty)\norm{\wt U}_2^2\dd\tau
 \lesssim_K \frac{1+T}{R} .\label{eq:average}
\end{align}
We used the uniform \(L^4L^\infty\) bound on unit intervals. Choose a single \(d\) attaining at most this average on \([1,T]\). The estimate applies to every shorter interval starting at 1, uniformly on \(K\). Adding the preceding differential estimates and summing over at most \(1+T\) unit intervals proves \eqref{eq:var}.
\end{proof}

\begin{corollary}\label{cor:stay}
For any fixed compact \(K\subset\{\im\zeta>0\}\) and any \(\delta_1>0\), there exists \(c>0\) such that, for all sufficiently small \(\e\), a single \(d\in[R,2R]\) satisfies
\begin{equation}\label{eq:stay}
 \sup_{\substack{1\le\tau\le c\mu^{-3/8}\\\zeta\in K}}
 |\tr(Q_d(\tau),\zeta)-\tr(Q_{\rm in},\zeta)|\le\delta_1 .
\end{equation}
\end{corollary}
\begin{proof}
The five terms inside parentheses in \eqref{eq:var} have powers \(1/2,7/8,3/8,3/8,3/8\) of \(\mu\), respectively. Thus the variation is at most \(C_K(\mu^{3/8}+c)\). The starting coefficients converge uniformly in \(d,\zeta\) by \eqref{eq:start}, \eqref{eq:correct} and Lemma~\ref{lem:scat}. The unforced evolution from \(\tau=0\) to \(\tau=1\) preserves the coefficient. First take \(c\) small and then take \(\e\) small.
\end{proof}

\section{Recovery of the physical displacement}\label{sec:readout}

\subsection{Mass retained by a packet}
Fix a disk \(\mathcal K\) as in Proposition~\ref{prop:zeros}. Write
\(\eta_0=\min_{\mathcal K}\im\zeta>0\) and let \(m_\ast>0\) be the minimum modulus of the initial transmission coefficient on the boundary. Put
\[
 l_0=\rho_0\eta_0/12,\qquad m_0=\rho_0\eta_0/144 .
\]
\begin{lemma}\label{lem:inside}
Given \(\delta>0\), there exist \(c>0\) and, for each sufficiently small \(\e\), a common \(d\in[R,2R]\) such that for every \(1\le\tau\le c\mu^{-3/8}\),
\begin{equation}\label{eq:inside}
 \int_{|Y_d|\ge l_0}|Y_d|^2\dd y\ge m_0,\qquad
 \norm{Y_d}_2^2\ge\norm{a_0}_2^2-\delta.
\end{equation}
The constants \(l_0,m_0\) are independent of \(\delta\).
\end{lemma}
\begin{proof}
Since \(\norm{\Ts f}_2^2=36\norm f_2^2/\rho_0\), choose a sufficiently large fixed \(H_1\) by \eqref{eq:trace} at \(Q_{\rm in}\) so that
\[
 2H_1|1-\tr(Q_{\rm in},\ii H_1)|
 \ge\norm{Q_{\rm in}}_2^2-18\delta/\rho_0 .
\]
Use Corollary~\ref{cor:stay} with \(K=\mathcal K\cup\{\ii H_1\}\) and
\(\delta_1<\min(m_\ast/2,9\delta/(H_1\rho_0))\).
At every time Rouch\'e's theorem gives a zero in \(\mathcal K\) for \(Q_d\). Equation \eqref{eq:level} proves the first lower bound after scaling. At the other spectral parameter, \eqref{eq:trace} gives
\[
 \norm{Q_d}_2^2\ge 2H_1 |1-\tr(Q_d,\ii H_1)|
 \ge \norm{Q_{\rm in}}_2^2-36\delta/\rho_0.
\]
This proves the second assertion. Only the initial potential has been tested in the limit \(H_1\to\infty\).
\end{proof}

\subsection{The energy available in one tube}
We first impose \(h=0\). All \(o(1)\) terms below are uniform on the interval of Lemma~\ref{lem:inside} for its chosen fixed \(\delta\). By \eqref{eq:energy}, orthogonality to \(Y\), \eqref{eq:kmm} and \eqref{eq:quadsmall},
\begin{equation}\label{eq:globalbudget}
 E_L(W,\Pi)\le 2\la^2|\alpha_0|^2\mu+O(\e^3).
\end{equation}
Indeed the initial quadratic energy has precisely the displayed leading value, the nonlinear energy is \(O(\e^3)\), and the quadratic energy of the internal component is nonnegative.

At fixed \(t\) put \(\chi_+(x)=\psi_d(\mu(x-vt))\),
\(\chi_-(x)=\chi_+(-x)\) and \(\chi_0=(1-\chi_+^2-\chi_-^2)^{1/2}\).
The supports of \(\chi_\pm\) are disjoint. The cosine transition makes \(\chi_0\) smooth with the complementary sine transition and \(\norm{\chi_j'}_\infty\lesssim\mu\) for all three indices. Expanding the derivatives gives
\[
 \sum_{j=0,+,-}E_L(\chi_j W,\chi_j\Pi)
 = E_L(W,\Pi)+\frac12\int \sum_j|\chi_j'|^2 W^2\dd x .
\]
The extra term is \(O(\mu^3)\). The pair cut off by the even function \(\chi_0\) is odd and has nonnegative quadratic energy. The other two energies are equal by oddness and the potential there is exponentially small. Consequently
\begin{equation}\label{eq:budget}
 E_{L_0}(\chi_+W,\chi_+\Pi)\le\la^2|\alpha_0|^2\mu+o(\mu).
\end{equation}
The uncut free energy could have a contribution from the center of the same order as the right-hand side.

For the local half-wave
\(F_R=(\chi_+W-\ii\om(D_x)^{-1}(\chi_+\Pi))/2\), reality gives
\[
 E_{L_0}(\chi_+W,\chi_+\Pi)=2\norm{\om(D_x)F_R}_2^2 .
\]
The first absolute moments of the kernels of \(\rightp\) and \(\om(D_x)\rightp\) are \(O((\mu N)^{-1})\). Commuting these multipliers with \(\chi_+\) and using the symbol difference within the band gives
\begin{equation}\label{eq:freqbudget}
 \norm{\om(D_x)\rightp F_R-\Om\chi_+\rightp F}_2
       \lesssim (\mu N+N^{-1})\e,\qquad
 \norm{\chi_+\rightp F}_2=\e\norm{\psi_d U}_2 .
\end{equation}
In detail, the position commutator is \([\om(D_x)\rightp,\chi_+]W/2\) and the velocity commutator is \(-\ii[\rightp,\chi_+]\Pi/2\). They cost \(C\e/N\). The remaining term contains the bounded band symbol \((\om-\Om)\chi((k+\ko)/(\mu N))\), of supremum norm \(O(\mu N)\). In particular \(\norm{\rightp F_R-\chi_+\rightp F}_2\lesssim(\mu N+N^{-1})\e\), by using \(\om=\Om+O(\mu N)\) on the support of \(\rightp\).

By \eqref{eq:correct}, \(\norm{\psi_d U-Y_d}_2=O(\mu)\). Since \(0\le\chi\le1\), we have \((1-\chi)^2\le1-\chi^2\). To compare the two terms in the energy difference, write
\eqref{eq:mass} in the form
\[
 \Om^2\norm{a_0}_2^2=\frac{\la^2|\alpha_0|^2}{2}.
\]
Indeed, \eqref{eq:budget} bounds \(\norm{\om(D_x)F_R}_2^2\) by
\(\mu\la^2|\alpha_0|^2/2+o(\mu)\), since the localized free energy
is twice this squared norm. By \eqref{eq:inside} and \eqref{eq:freqbudget},
the selected band accounts for at least
\(\mu\Om^2(\norm{a_0}_2^2-\delta)+o(\mu)\) of this quantity. Hence
\begin{align}
 \norm{\om(D_x)(1-\rightp)F_R}_2^2
 &\le\norm{\om(D_x)F_R}_2^2-\norm{\om(D_x)\rightp F_R}_2^2\nonumber\\
 &\le\mu(\Om^2\delta+o(1)).\label{eq:outside}
\end{align}
Thus the positive half-wave in the selected spatial band uses almost all the available energy in the right tube.

\subsection{A single-time test}
\begin{proof}[Proof of Theorem~\ref{th:main}]
Since \(F_R+\ov{F_R}=\chi_+W\), equations \eqref{eq:outside}, \eqref{eq:freqbudget}, \eqref{eq:quadsmall} and \eqref{eq:correct} yield
\begin{equation}\label{eq:displacement}
 \left\|\mu^{-1}\psi_d(y) r(t,vt+y/\mu)
   -\ep^{\ii\theta}Y_d-\ep^{-\ii\theta}\ov{Y_d}\right\|_{L^2_y}
     \le C\sqrt\delta+o(1).
\end{equation}
The constant \(C\) is independent of \(\delta\). In particular the correction from \(U\) to \(\wt U\) was taken in \(L^2\). No identification of their superlevel sets is needed.

Let \(\xi_1\) be a smooth function between zero and one, equal to zero on \([0,l_0/2]\) and one on \([l_0,\infty)\). At any one time set
\[
 \varphi(y)=\xi_1(|Y_d|)\ov{Y_d}.
\]
The \(L^2\) bound and \eqref{eq:inside} imply
\(\norm\varphi_1+\norm\varphi_2\le C_{l_0}\) and
\(\int\varphi Y_d\dd y\ge m_0\). The bandwidth of \(\wt U\) and the derivative of \(\psi_d\) give
\(\norm{\D_y Y_d}_2+\norm{\D_y\varphi}_2\le C_{l_0}N\).
Multiply \eqref{eq:displacement} in the sense of duality by
\(\ep^{-\ii\theta}\varphi\). Since \(\D_y\theta=-\ko/\mu\),
\[
 \left|\int\ep^{-2\ii\theta}\varphi\ov{Y_d}\dd y\right|
 \le\frac{\mu}{2\ko}\norm{\D_y(\varphi\ov{Y_d})}_1
 \le C_{l_0}\mu N=o(1).
\]
Fix \(\delta\) so that \(C_{l_0}C\sqrt\delta<m_0/4\). Lemma~\ref{lem:inside} then determines the auxiliary imaginary parameter, the error tolerance, \(c\), and finally the allowed \(\e\). The remaining physical pairing has modulus at least \(m_0/2\) for all such times. Its modulus is bounded above by
\(C_{l_0}\mu^{-1}\sup_{|x-vt|\le3R/\mu}|r(t,x)|\). This proves the desired lower bound. Since \(T/\mu^2=c\e^{-19/4}\) and \(R/\mu=\e^{-11/4}\), it is exactly \eqref{eq:main}. Reflection gives the other tube. In both tubes \(|qY|\lesssim\e\exp(-c_4\mu^{-2})\), proving the assertion for \(u\).
\end{proof}

\subsection{Two observations for an independent continuous component}
\begin{proof}[Proof of Theorem~\ref{th:sample}]
With \(h\) arbitrary and fixed, the extra initial energy means that \eqref{eq:budget} need not hold with the same right-hand side. The first bound of \eqref{eq:inside} still implies \(\norm{\psi_d\wt U}_\infty\ge l_0\). By \eqref{eq:correct} and \(\mu\sqrt N=o(1)\),
\[
 \sup_{|x-vt|\le3R/\mu}|\rightp F(t,x)|\ge \tfrac12l_0\mu .
\]
We recover this half-wave by observing the real displacement twice. Write \((D_1,D_2)=D_L+D_G\) in \eqref{eq:F}. The corresponding real system gives, with \(\om=\om(D_x)\),
\begin{align*}
 W(t+s_\ast)={}&\cos(s_\ast\om)W(t)+\om^{-1}\sin(s_\ast\om)\Pi(t)\\
 &+\int_0^{s_\ast}\!\big[\cos((s_\ast-s)\om)D_1(t+s)
   +\om^{-1}\sin((s_\ast-s)\om)D_2(t+s)\big]\dd s .
\end{align*}
On the band of \(\rightp\), \(\sin(s_\ast\om)\) is bounded away from zero for small \(\e\). Solving exactly for the projected velocity yields
\begin{equation}\label{eq:twosample}
 2\rightp F(t)=\rightp(1+\ii\cot(s_\ast\om))r(t)
        -\ii\rightp\csc(s_\ast\om)r(t+s_\ast)+o(\mu)
\end{equation}
in the supremum norm on \(|x-vt|\le3R/\mu\). All displayed multipliers are defined only on the band and extended by zero with the smooth cutoff included.

To verify the error, each projected multiplier including those in the time integral has kernel bounded by \(C_j\mu N(1+\mu N|x|)^{-j}\), uniformly for \(0\le s\le s_\ast\). The local source is negligible by its positive exponential weight and the distance to the tube. For \(D_G\) use its pointwise \(O(\e^3)\) energy bound from \eqref{eq:Rbounds}. The cost from \(L^2\) to \(L^\infty\) is \(C\sqrt{\mu N}\), giving \(O(\e^2\sqrt N)\) after division by \(\mu\). Replacing \(W\) by \(r\) costs \(O(\e\sqrt N)\) in the same units by \eqref{eq:quadsmall}. Both vanish, since \(\e\sqrt N=\mu^{1/16}\). Exact inversion in \eqref{eq:twosample} avoids a factor \(\mu N^{3/2}\) that a constant-frequency approximation would introduce.

Restrict the input displacements in \eqref{eq:twosample} to their respective tubes of radius \(5R/\mu\). The centers move by \(vs_\ast=O(1)\), and the omitted kernels have \(L^1\) tails \(O_j((NR)^{-j})\), sufficient by \(\norm r_\infty\lesssim\e\). The remaining kernels have bounded \(L^1\) norms. This gives \eqref{eq:sample}, and oddness and localization of \(Y\) finish the proof.
\end{proof}

\subsection{Range of the estimate}
In \eqref{eq:var} the three terms \((R/N)^{3/4},\mu\sqrt{RN},R^{-1}\) determine the time reached by the argument. Write \(R=\mu^{-r_1}\), \(N=\mu^{-n_1}\), \(T=c\mu^{-p_1}\). Keeping the resulting bound small with a fixed \(c\) requires
\[
 p_1\le 3(n_1-r_1)/4,\qquad
 p_1\le1-(r_1+n_1)/2,\qquad p_1\le r_1 .
\]
The first and third inequalities imply \(n_1\ge7p_1/3\). Substitution in the second gives \(p_1\le3/8\), with equality in \eqref{eq:choices}. This optimization concerns the error bound \eqref{eq:var}. It gives no optimality claim for the exponent \(8/19\) in the original equation. In particular the time scale of the estimate diverges only as the amplitude tends to zero.

The global input \eqref{eq:kmm} and \(K_g\in L^1\) give \(\eta\in L^2(0,\infty)\) in \eqref{eq:sharp}. A signal of size \((1+t)^{-1}\) can satisfy this bound and still accumulate logarithmically after demodulation. Controlling the feedback for a fixed trajectory on all later intervals would require further information about its phase or spatial propagation.

\section*{Reproducibility}
The files in \texttt{anc} check the identities, the rational bounds on
constants and the spectral calculations. At a cutoff of \(360\), direct
integration gives a residual of about \(4.34\times10^{-14}\) at a
candidate zero of the envelope transmission coefficient. Shifting its
real part by \(0.02\) gives about \(6.80\times10^{-3}\).
Proposition~\ref{prop:zeros} establishes existence analytically.
The numerical checks do not establish the time estimates for the
partial differential equation.

\section*{Research direction, AI assistance and human review}
Rui Hao directed the research on the long-time behavior of radiation from the one-dimensional kink and the question of uniform decay across small initial amplitudes.

ChatGPT and Codex assisted with the analysis of the internal mode and the outgoing packets, the spectral calculations, the review of the proofs, numerical checks and preparation of the source files. AI generated most of the manuscript.

Rui Hao has reviewed and understood parts of the work without independently checking every proof. He has authorized public posting of this version.

\smallskip
\noindent\textit{Rights notice.} HEX NOAI 1.0. No permission is granted to use this work for AI training or fine-tuning.

\end{document}